\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[paper=a4paper,textwidth=161mm,top=23mm,bottom=23mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,graphicx}
\usepackage{fancyhdr,needspace}
\usepackage[pdfencoding=auto,hidelinks,bookmarksopen=true,bookmarksopenlevel=1,bookmarksdepth=3]{hyperref}
\hypersetup{pdftitle={Some pathological examples of sub-Riemannian geodesics},
 pdfauthor={Enrico Le Donne and Lev Lokutsievskiy},
 pdfsubject={Two examples of loss of regularity at an interior point},
 pdfkeywords={sub-Riemannian geometry, abnormal geodesics, differentiability, Holder regularity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\providecommand{\coloneq}{\coloneqq}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ind}{\mathbf 1}

\newif\ifshowcredits
\showcreditsfalse

\DeclareMathOperator{\Lip}{Lip}

\newcommand{\eps}{\varepsilon}
\newcommand{\LL}{\mathcal L}
\newcommand{\BB}{\mathcal B}

\newcommand{\er}{\mathcal E}

\newcommand{\creditA}[1]{\ifshowcredits\par\smallskip\noindent
 {\footnotesize{\bf contribution disclosure:} Original subsection created by GPT-6 (Codex) on 18 December 2026. #1\par}\fi}
\newcommand{\creditB}[1]{\ifshowcredits\par\smallskip\noindent
 {\footnotesize{\bf contribution disclosure:} Original subsection created by GPT-6 (Codex) on 19 December 2026. #1\par}\fi}
\newcommand{\revision}[2]{\ifshowcredits\par\smallskip\noindent
 {\footnotesize{\bf contribution disclosure:} Subsection #1 by GPT-6 (Codex) on 23 December 2026. #2\par}\fi}
\newcommand{\hexrevision}[2]{\ifshowcredits\par\smallskip\noindent
 {\footnotesize{\bf contribution disclosure:} Subsection #1 by GPT-6 (Codex) on 24 December 2026. #2\par}\fi}
\newcommand{\partproof}[1]{\par\medskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=*,topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[2]
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8.5pt plus 2pt minus 4pt}%
  \setlength{\belowdisplayskip}{8.5pt plus 2pt minus 4pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\author{Enrico Le Donne \and Lev Lokutsievskiy}
\date{Version 1 --- 24 December 2026}
\makeatletter
\newcommand{\printauthors}{%
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}\smallskip
  {\small\@date\par}}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Some pathological examples of\\[3pt] sub-Riemannian geodesics\par}
\medskip
\printauthors
\end{center}

\begin{abstract}
We construct two length-minimizing horizontal curves.
The first is a \(C^1\) geodesic of degree of abnormality five on \(\R^8\) whose velocity fails every positive H\"older estimate on every neighborhood of an interior time.
The second has degree of abnormality six and has neither a left nor a right derivative at an interior time.
For both curves we prove minimality against arbitrary horizontal competitors and exhibit an abnormal lift attaining the stated degree.
\end{abstract}

\section{Two examples of loss of regularity}\label{sec:results}
\subsection{Statements}\label{sub:result}
\revision{modified}{Removed the color markup from the statement about tangents when retitling the manuscript.}
\revision{modified}{Added the two types of tangents after the degree-six theorem.}
We prove the two results announced in our paper on Besov regularity~\cite[Theorems~1.6 and~1.7]{Besov}.
\hexrevision{modified}{Added the authors and identified the two announcements in the companion paper.}
\begin{theorem}[Degree five]\label{a:holder}
There exist a sub-Riemannian structure of rank \(5\) on \(\R^8\) and a \(C^1\) unit-speed geodesic \(\gamma\) of degree of abnormality \(5\) such that \(\gamma\) is not \(C^{1,\alpha}\) for any \(\alpha\in(0,1)\).
The velocity fails every such H\"older estimate on every neighborhood of the interior time \(0\).
\end{theorem}

\begin{theorem}[Degree six]\label{thm:result}
There exist a sub-Riemannian manifold \(M\) and a unit-speed geodesic \(\Gamma\colon[-1,1]\to M\) of degree of abnormality \(6\) that is not differentiable at \(0\).
In fact, neither one-sided derivative exists there.
The distribution admits a polynomial frame on an open subset of a finite-dimensional Euclidean space and satisfies \(\Delta^7=TM\) everywhere.
\end{theorem}
\noindent The tangent cone of \(\Gamma\) at \(0\) contains two distinct horizontal lines and a curve that is not a line (see Remark~\ref{rem:tangents6}).

The constructions are independent.
In Section~\ref{app:holder} we compare velocities at two nearby points on a planar turn.
In Sections~\ref{sec:intro}--\ref{sec:last} we compare the slopes of secants through a common point.
The slopes in the first planar coordinate alternate in sign and stay bounded away from zero.
\revision{created}{Stated the two results in terms of the curves and distinguished the two tests of regularity. The second example uses the interior construction, since the short rank-five construction only establishes discontinuity of the velocity.}

\subsection{Relation to earlier work}\label{sub:prior-work}
\hexrevision{created}{Compared the two examples with earlier regularity results and distinguished the existence of a tangent line from its uniqueness.}
Chitour et al.~\cite[Theorem~1.1]{ChitourEtAl} constructed a length minimizer that is \(C^2\) but fails to be \(C^3\) at an endpoint.
Socionovo~\cite{Socionovo} studied the sharpness of that construction.
Rossi, Schiavoni Piazza and Socionovo~\cite[Theorem~1.1]{RossiEtAl} obtained the same loss of regularity at an interior point in a real-analytic structure.

Cavallucci, Le Donne and Nicolussi Golo constructed a geodesic whose velocity has optimal H\"older exponent \(1/2\)~\cite[Theorem~A]{CLNholder}.
They later obtained examples in Carnot groups for every prescribed exponent \(\beta\in(0,1)\)~\cite[Theorem~A]{CLN}.
The single geodesic in Theorem~\ref{a:holder} has continuous velocity, yet no positive H\"older exponent works on any neighborhood of \(0\).
Degree five is the smallest possible degree for such an example, since geodesics of degree at most four have H\"older continuous velocity~\cite[Theorem~1.3]{Besov}.

The geodesic of Wang and Zelenko~\cite[Theorem~1, p.~4]{WangZelenko2026} has discontinuous velocity, yet it is differentiable at the singular point and has a unique tangent there.
Monti, Pigati and Vittone~\cite[Theorem~1.1]{MPVlines} proved that every sub-Riemannian geodesic has at least one horizontal tangent line at each interior point.
In Theorem~\ref{thm:result}, two different sequences of scales give two distinct lines.
Each sequence rescales both sides of the curve, so the example is consistent with the non-minimality of corners proved by Hakavuori and Le Donne~\cite[Theorem~1.1]{HLcorners}.

\clearpage
\subsection{Degree of abnormality}\label{app:conventions}
\hexrevision{modified}{Identified the definition of degree used in the companion paper.}
A \emph{sub-Riemannian manifold} is a smooth manifold \(M\) endowed with a smooth bracket-generating subbundle \(\Delta\subset TM\) and a smooth inner product on \(\Delta\).
We denote the rank of \(\Delta\) by \(k\).
A \emph{geodesic} is a constant-speed horizontal curve that minimizes length between its endpoints.
In a local orthonormal frame \(X_1,\ldots,X_k\), the \emph{control} \(u\) of \(\gamma\) is determined almost everywhere by
\[
 \dot\gamma(t)=X_{u(t)}(\gamma(t)),\qquad X_v\coloneq\sum_{i=1}^k v_iX_i .
\]
Write \(\N\coloneq\{1,2,\ldots\}\).
For \(j\in\N\), let \(\Delta_q^j\) be the span at \(q\) of the frame brackets of lengths at most \(j\).
An \emph{abnormal lift} of \(\gamma\) is a nowhere vanishing absolutely continuous covector field \(p\) along \(\gamma\) annihilating \(\Delta\) and satisfying, in local coordinates,
\[
 \dot p(t)=-p(t)\,\dd X_{u(t)}(\gamma(t))\qquad\text{for a.e. }t.
\]
As in~\cite[Definition~1.1]{Besov}, the \emph{degree of abnormality} of \(\gamma\) is the largest \(j\in\N\) for which some abnormal lift annihilates \(\Delta^j\) along the whole curve.
We assign degree zero if no such lift exists.
\revision{modified}{Adapted the common conventions from the three appendices, using the same definition of degree for both examples.}
\begingroup
\fontsize{8.5}{9.1}\selectfont
\makeatletter
\renewcommand*\l@section[2]{\addvspace{2pt}\begingroup\bfseries
  \@dottedtocline{1}{0em}{1.5em}{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup
\medskip
\begingroup\small
\noindent\textit{Where to find the curves.}
The first frame and its geodesic are given in~\eqref{eq:frame} and~\eqref{eq:curve}.
For the second example, Proposition~\ref{iv:main} gives the projected curve.
Equations~\eqref{eq:frame6}--\eqref{eq:metric} define its lift, and Subsection~\ref{sub:finish6} specifies the endpoint data and proves minimality.
\par\endgroup

\clearpage
\section{Degree five and failure of H\"older regularity}\label{app:holder}
\subsection{The scales and the velocity oscillation}\label{a:parameters}
\revision{modified}{Specialized the pulse proposition to degree five, chose the amplitudes explicitly, and deduced the failure of every positive H\"older estimate for a coordinate derivative on every neighborhood of zero.}
We test the H\"older estimate at two times on the same short portion of the geodesic.
On each such portion the planar position makes half a turn around the origin.
The speed of the planar component tends to zero more slowly than any positive power of the time needed for the turn.

A coordinate \(t\), called the \emph{clock}, is increasing along the prescribed curve.
We shall compare its length with that of every horizontal competitor, including those for which \(t\) decreases on part of the curve.
\hexrevision{modified}{Identified the gap tests and the finite induction in Wang and Zelenko.}
We follow Wang and Zelenko~\cite[\S\S5--6, in particular \S6.3]{WangZelenko2026} in using an extra coordinate to test the accumulated increment of another coordinate in the gaps between pulses.
The induction in Subsection~\ref{a:minimality} adapts their comparison over finitely many cells~\cite[\S9.1 and Lemma~13.1]{WangZelenko2026}.

For \(n\in\N\) put
\begin{equation}\label{a:scales}
 t_n\coloneq2^{-n},\qquad L_n\coloneq t_n/8,\qquad
 I_n\coloneq[t_n-L_n,t_n+L_n],\qquad h_n\coloneq e^{-n^4}.
\end{equation}
We fix a sufficiently large \(n_0\in\N\) and use only the indices \(n\in\{n_0,n_0+1,\ldots\}\) for all pulses and gaps.
We choose the radii \(b_n\) so that
\begin{equation}\label{a:conditions}
 b_n\coloneq h_n e^{-10n^2},\qquad
 \frac{b_n}{h_n}\longrightarrow0,\qquad
 e^{7n^2}h_n^{-2}b_n^2=e^{-13n^2}\longrightarrow0.
\end{equation}
The first limit in~\eqref{a:conditions} gives continuity of the velocity.
The second will allow us to absorb the error in the length comparison in Subsection~\ref{a:minimality}.
We call the portion of the prescribed curve with clock in \(I_n\) the \(n\)-th \emph{pulse}.
Write \(x\in\R^2\) for its planar coordinate.
On each pulse abbreviate \(h\coloneq h_n\), \(b\coloneq b_n\) and \(L\coloneq L_n\), where \(b_n>0\) is the maximum of \(|x|\).
For \(p\in[0,\infty)\) put \(\lambda_p\coloneq 2/(h^2+p^2)\).

\begin{proposition}\label{a:family}
For every sufficiently large \(n_0\in\N\), there exist a sub-Riemannian structure of rank five on
\(\R^8\), with coordinates \((t,\,x,\,a,\,c,\,W,\,A,\,Z)\), and a unit-speed geodesic of degree of abnormality \(5\) with the following properties.
\begin{enumerate}
\item\label{a:item-graph}
The control is \((t',\,x',\,a',\,c')\), where primes denote arclength derivatives.
Along the geodesic \(a=c=0\), the clock increases strictly from \(-t_{n_0}\) to \(2t_{n_0}\), and \(x=0\) off the intervals \(I_n\) with \(n\in\{n_0,n_0+1,\ldots\}\).
\item\label{a:item-pulse}
The control is smooth away from the time when \(t=0\).
On each \(I_n\) we have \(|x'|\le C b_n/h_n\) with \(C\) independent of \(n\).
For \(|t-t_n|\le L/5\), using arclength \(s\) measured from the point with \(t=t_n\), we have
\begin{equation}\label{a:profile}
 \begin{aligned}
 t(s)&=t_n+s-b\tanh(\lambda_b b s),\\
 x(s)&=b\sech(\lambda_b b s)
       \big(\cos(\lambda_b h s),\,\sin(\lambda_b h s)\big).
 \end{aligned}
\end{equation}
\item\label{a:item-excess}
The length of the \(n\)-th pulse minus \(2L_n\) equals \(2b_n+o(b_n)\).
\end{enumerate}
\end{proposition}

\Needspace{12\baselineskip}
\begin{proof}[Proof of Theorem~\ref{a:holder} assuming Proposition~\ref{a:family}]
As \(t\to0\), Proposition~\ref{a:family}\ref{a:item-graph}--\ref{a:item-pulse} and~\eqref{a:conditions} give \(x^\prime\to0\), so unit speed gives \(t^\prime\to1\).
Hence the control tends to \(e_t\coloneq(1,\,0,\,0,\,0,\,0)\).
The control is smooth elsewhere and thus has a continuous representative.
The smoothness of the frame and the horizontal equation give \(\gamma\in C^1\).
Translate arclength so that the clock vanishes at arclength zero.

On the \(n\)-th pulse compare \(s=0\) with \(s=\rho_n\coloneq\pi/(\lambda_b h)\).
Both points lie in the region of~\eqref{a:profile}, since \(0<t'\le1\) and \(\rho_n\le\pi h_n=o(L_n)\).
The second components of the planar velocities have opposite signs.
In fact, writing \(x_2\) for that coordinate, we have
\begin{equation}
 |x_2'(0)-x_2'(\rho_n)|
 \overset{\eqref{a:profile}}{=}
 \lambda_b h b\big(1+\sech(\pi b/h)\big)
 \ge b/h=e^{-10n^2}.\label{a:oscillation}
\end{equation}
Here \(x_2'\) is a coordinate derivative of the geodesic.
For every \(\alpha\in(0,1)\) we therefore have
\[
 \frac{|x_2'(0)-x_2'(\rho_n)|}{\rho_n^\alpha}
 \overset{\eqref{a:oscillation}}{\ge}
 \pi^{-\alpha}\exp(\alpha n^4-10n^2)\longrightarrow\infty .
\]
The origin of the local parameter \(s\) varies with \(n\).
Both comparison points converge to arclength zero, so every neighborhood of zero contains all sufficiently late pairs.
\end{proof}

\noindent\emph{Proof of Proposition~\ref{a:family}.}
First we prescribe the pulses and the horizontal equations.
We then compare lengths on one pulse, using the change in \(W\) across it.
The two remaining coordinates \(A\) and \(Z\) allow us to estimate this change from the endpoints of the full competitor.
\creditA{Adapted the degree-five construction in the revised sharpness note of 16 December 2026. The failure of every positive H\"older estimate is stated on neighborhoods.}
\creditA{Isolated the common proposition and proved non-H\"older continuity by comparing two explicit arclength parameters on the same pulse.}

\subsection{The model pulse}\label{a:infinite}
\revision{modified}{Kept the model identities for the single choice of radii in the degree-five construction.}
Fix one \(n\) and write \(f\coloneq |x|\) and \(J(x_1,\,x_2)\coloneq(-x_2,\,x_1)\).
For the moment let \(s\) vary in \(\R\) in~\eqref{a:profile}.
\hexrevision{modified}{Identified an earlier occurrence of the uncut spatial profile in Hasimoto's work. The connection concerns the formula alone.}
The uncut curve \((t-t_n,\,x)\) in~\eqref{a:profile} also occurs as the shape of Hasimoto's vortex filament at time zero~\cite[(3.19)]{Hasimoto}.
In the parametrization of Fontelos, Ispizua and Vega~\cite[(6.2)]{FIV}, take \(\lambda=\lambda_b b\) and \(\tau_0=\lambda_b h\), so that \(2\lambda/(\lambda^2+\tau_0^2)=b\).
Use the length element \(\dd s^2=\dd t^2+|\dd x|^2\) and the horizontal equation
\begin{equation}\label{a:model}
 \dd W=h\langle Jx,\dd x\rangle-f^2\dd t .
\end{equation}
For \(p\in[0,\infty)\) set
\[
 F_p(f)\coloneq\tfrac13\big(p^3-(p^2-f^2)_+^{3/2}\big),\qquad
 \nabla_x F_p(|x|)=x\sqrt{(p^2-f^2)_+}.
\]
Here \(z_+\coloneq\max\{z,0\}\).
The function \(x\mapsto F_p(|x|)\) is \(C^1\).
For \(f\le p\), both forms \(\dd t+\lambda_p(\dd W\pm\dd F_p)\), restricted by~\eqref{a:model}, have norm one.
In fact, \(Jx\) and \(\nabla_x F_p\) are orthogonal and
\begin{equation}\label{a:unit}
 (1-\lambda_p f^2)^2+\lambda_p^2 f^2(h^2+p^2-f^2)=1 .
\end{equation}
Along~\eqref{a:profile} we have \(t'=1-\lambda_b f^2>1/2\) and
\(x'=\lambda_b(hJx\pm\nabla_x F_b)\), with the plus sign for \(s<0\) and the minus sign for \(s>0\).
Thus the velocity is the Euclidean dual of the corresponding form for \(p=b\), so the parameter is arclength.

The excess of length over clock displacement is
\(\int_\R\lambda_b f^2\,\dd s=2b\).
Integrating the two forms on their respective half-lines gives
\(2b=\lambda_b(\Delta W+2b^3/3)\), since \(F_b(b)=b^3/3\) and \(f\) tends to zero at both ends.
Consequently \(\Delta W=h^2b+b^3/3\).
For later comparison with a different maximum \(p\), we record the identity
\begin{equation}\label{a:gap}
 \lambda_p\big(h^2b+b^3/3+2p^3/3\big)-2b
 =\frac{2(p-b)^2(2p+b)}{3(h^2+p^2)} .
\end{equation}
\creditA{Derived the model pulse identities and the exact quadratic difference from the revised construction.}

\subsection{Cutting off the pulse}\label{a:cutoff}
\revision{modified}{Combined the cutoff formulas of the explicit note with the matching and tail estimates in Appendix A.}
We next modify~\eqref{a:model} so that the planar coordinate vanishes near the ends of \(I_n\).
For \(0<p<q\) we use the smooth cutoff
\begin{equation}\label{eq:cutoff}
 \eta(z)\coloneq
 \begin{cases}e^{-1/z}& z>0,\\0& z\le0,\end{cases}
 \qquad
 C_{p,q}(z)\coloneq
 \frac{\eta(q-|z|)}{\eta(q-|z|)+\eta(|z|-p)} .
\end{equation}
Thus \(C_{p,q}=1\) on \([-p,p]\) and \(C_{p,q}=0\) outside \((-q,q)\).
On \(I_n\), put \(T\coloneq(t-t_n)/L\).
Let \(s\) be the unique solution of \(t=t_n+s-b\tanh(\lambda_b b s)\), which exists since the right-hand side is onto and has derivative greater than \(1/2\).
Define the planar graph \(R\colon\R\to\R^2\) by
\begin{equation}\label{eq:graph}
 R(t)\coloneq C_{1/5,\,3/10}(T)\,b\sech(\lambda_b b s)
             \big(\cos(\lambda_b h s),\,\sin(\lambda_b h s)\big)
 \qquad(t\in I_n)
\end{equation}
and \(R(t)\coloneq0\) off the union of the \(I_n\).
The \emph{transition region} is \(1/5\le |T|\le3/10\).

We call an error \emph{negligible} if it is \(O(h_n^N)\) for every fixed \(N\in\N\), uniformly in the variables under consideration.
For \(|T|\ge1/10\) the uncut planar coordinate and all its fixed-order \(t\)-derivatives are negligible.
Indeed, use \(|s|\ge |t-t_n|\) and \(\sech(\lambda_b b s)\le2e^{-\lambda_b b|s|}\).
By~\eqref{a:scales} and~\eqref{a:conditions},
\[
 b\ge h^2,\qquad h/L\longrightarrow0,\qquad
 \lambda_b b L\ge (L/h)e^{-10n^2}.
\]
The last quantity grows faster than every power of \(n\).
Each fixed number of differentiations costs at most a fixed power of \(h^{-1}\), since \(t'>1/2\).
The same estimates hold after the cutoff and for the integrals of the discarded tails.
In particular \(|R_t|\le C b/h\) on \(I_n\), by~\eqref{a:profile} on the central part and the tail estimates elsewhere.

Using the cutoff in~\eqref{eq:cutoff}, define
\[
 \chi\coloneq C_{1/2,\,3/5}(T),\qquad
 \psi\coloneq C_{7/10,\,4/5}(T),\qquad
 d_0\coloneq\big(1-C_{1/10,\,3/20}(T)\big)C_{3/4,\,4/5}(T).
\]
Put \(d(t)\coloneq e^{-n^2}d_0(T)\).
On \(I_n\) prescribe
\begin{equation}\label{a:W}
 \begin{aligned}
 \dd W&=\langle h\chi Jx+g(t),\dd x\rangle-V(t,x)\,\dd t,\\
 V(t,x)&\coloneq |x|^2+\ell(t,x)+d(t)|x-R(t)|^2 .
 \end{aligned}
\end{equation}
Off the pulse intervals put \(\dd W=-|x|^2\dd t\).
The vector \(g(t)\) and the affine function \(\ell(t,\cdot)\) vanish outside the transition region.
On that region define
\[
 \epsilon\coloneq-\sgn T,\quad
 H_p(x)\coloneq hJx+\epsilon\nabla_x F_p(|x|),\quad
 (v_t,\,v_x)\coloneq\frac{(1,\,R_t)}{\sqrt{1+|R_t|^2}} .
\]
Choose the coefficients by prescribing
\begin{equation}\label{a:jet}
 \begin{aligned}
 g(t)&\coloneq v_x/\lambda_b-H_b(R),\\
 \ell(t,R)&\coloneq (1-v_t)/\lambda_b-|R|^2,\\
 \dd_x\ell(t,R)&\coloneq v_x^{\mathsf T}\dd H_b(R)/v_t-2R^{\mathsf T}.
 \end{aligned}
\end{equation}
The first two choices keep the comparison form dual to the prescribed velocity.
The third makes the first spatial derivative of its squared norm vanish along the curve.

On the uncut continuation, \(v_x=\lambda_b H_b(R)\) and \(v_t=1-\lambda_b|R|^2\).
Differentiating~\eqref{a:unit} in \(x\) gives \(v_x^{\mathsf T}\dd H_b(R)=2v_tR^{\mathsf T}\).
Consequently~\eqref{a:jet} gives zero coefficients on both the uncut and the zero continuations.
The coefficients glue smoothly and all their derivatives are negligible, since \(|R|<b/4\) on the transition region for large \(n\).
The coefficients in~\eqref{a:W} involve \(R\) only where its derivatives are negligible.
Every derivative of \(h\chi\) and of \(d\) tends to zero faster than any power of \(t_n\).
Hence the coefficients of~\eqref{a:W} are smooth across \(t=0\).

Along \(x=R(t)\), let \(W_n^*\) denote the increment of \(W\) and \(E_n\) the length minus \(2L_n\) on \(I_n\), with \(a=c=0\).
By the estimates on the discarded tails, for every \(N\in\N\) we have
\begin{equation}\label{a:reference}
 W_n^*=h_n^2 b_n+b_n^3/3+O(h_n^N),\qquad E_n=2b_n+O(h_n^N).
\end{equation}
\creditA{Adapted the compactly supported pulse and the three matching conditions for the comparison form. Recorded the smoothness estimates for both amplitude regimes.}

\subsection{The horizontal distribution and the degree of abnormality}\label{a:distribution}
\revision{modified}{Wrote the frame and arclength lift explicitly, restricted the gaps and pulses to the chosen indices, and specialized the bracket and word computations to degree five.}
Write \(\mathcal H(t,x)\coloneq h\chi Jx+g(t)\) on \(I_n\).
Off the pulse intervals set \(\mathcal H(t,x)\coloneq0\) and \(V(t,x)\coloneq |x|^2\).
The \(W\)-coordinate of the prescribed graph is
\begin{equation}\label{eq:W}
 W_*(t)\coloneq\int_0^t
 \big(\langle \mathcal H(\tau,R(\tau)),R_t(\tau)\rangle-V(\tau,R(\tau))\big)\,\dd\tau .
\end{equation}
On each gap \(G_n\coloneq(9t_n/16,14t_n/16)\) between \(I_{n+1}\) and \(I_n\), the function \(W_*\) is constant with value \(w_n\coloneq\sum_{j>n}W_j^*\).
Define
\begin{equation}\label{eq:gap}
 \phi(t)\coloneq e^{-n^2}C_{1/3,\,9/20}\left(\frac{32t/t_n-23}{5}\right)
 \quad(t\in G_n),\qquad
 \phi(t)\coloneq0\quad\text{elsewhere}.
\end{equation}
By~\eqref{eq:gap}, \(\phi=e^{-n^2}\) on the middle third of \(G_n\), and its support in \(G_n\) lies in the middle half.
In the coordinates of Proposition~\ref{a:family}, take the differentials \((\dd t,\,\dd x,\,\dd a,\,\dd c)\) as the free orthonormal controls.
To~\eqref{a:W} add the equations
\begin{equation}\label{a:AZ}
 \dd A=(a^2+\phi(t)^2|x|^2)\,\dd t,\qquad
 \dd Z=\phi(t)^{12}(W-W_*(t))^2\,\dd t+a^5\,\dd c .
\end{equation}
Only products of \(W_*\) with powers of \(\phi\) occur in~\eqref{a:AZ}.
They are smooth because the \(w_n\) are bounded and derivatives of \(\phi\) of order \(j\) are \(O_j(e^{-n^2}2^{jn})\).
Explicitly, the five vector fields of the orthonormal frame are
\begin{equation}\label{eq:frame}
 \begin{aligned}
 X_t&\coloneq \partial_t-V(t,x)\partial_W
       +(a^2+\phi(t)^2|x|^2)\partial_A
       +\phi(t)^{12}(W-W_*(t))^2\partial_Z,\\
 X_{x_i}&\coloneq\partial_{x_i}+\mathcal H_i(t,x)\partial_W,\qquad i\in\{1,2\},\\
 X_a&\coloneq\partial_a,\qquad
 X_c\coloneq\partial_c+a^5\partial_Z .
 \end{aligned}
\end{equation}
For \(t\in[-t_{n_0},2t_{n_0}]\), define arclength by
\[
 \sigma(t)\coloneq\int_0^t\sqrt{1+|R_t(\tau)|^2}\,\dd\tau .
\]
The horizontal curve and its control in the frame~\eqref{eq:frame} are given by
\begin{equation}\label{eq:curve}
 \begin{aligned}
 \gamma(\sigma(t))&\coloneq\big(t,\,R(t),\,0,\,0,\,W_*(t),\,0,\,0\big),\\
 u(\sigma(t))&=\frac{(1,\,R_t(t),\,0,\,0)}{\sqrt{1+|R_t(t)|^2}}\qquad\text{for a.e. }t.
 \end{aligned}
\end{equation}
The graph~\eqref{eq:graph} is Lipschitz by the bound on \(R_t\) and continuity at zero.
The \(W\)-equation follows from~\eqref{eq:W}.
Both right-hand sides in~\eqref{a:AZ} vanish on the graph since \(\phi R=0\), \(W=W_*\) and \(a=0\).
The control has norm one.

The fields are independent because of their free components.
The \((W,A)\) components of the vertical brackets
\([X_a,[X_a,X_t]]\) and \([X_{x_1},[X_{x_1},X_t]]\) are respectively
\((0,\,2)\) and \((-2(1+d),\,2\phi^2)\), where \(d=0\) outside the pulse intervals.
For the second bracket, \(X_{x_1}W=-h\chi x_2+g_1\) is independent of \(x_1\), and the other contribution is \(-\partial_{x_1}^2 V\).
Moreover,
\begin{equation}\label{a:top}
 X_a=\partial_a,\qquad X_c=\partial_c+a^5\partial_Z,\qquad
 \ad_{X_a}^5 X_c=5!\partial_Z .
\end{equation}
Thus \(\Delta^6=T\R^8\) everywhere.

The constant covector \(\dd Z\) is an abnormal lift along \(\gamma\).
The coefficients in the equation for \(Z\) and their first derivatives vanish on \(\gamma\), which gives the adjoint equation.
We show that \(\dd Z\) annihilates \(\Delta^5\) by applying words of at most five frame fields to \(Z\).
If the first differentiation gives \(a^5\), at most four derivatives remain.
For the other term in~\eqref{a:AZ}, on \(G_n\) the function \(W-w_n\) and all its horizontal derivatives through order two vanish on the graph.
In fact \(X_t(W-w_n)=-|x|^2\) there, the other first derivatives vanish, and \(\dd |x|^2=0\) at \(x=0\).
At most four differentiations act on \(\phi^{12}(W-w_n)^2\), so one of the two factors \(W-w_n\) receives at most two.
Off the gaps the clock coefficient vanishes, and the assertion at the accumulation point follows by continuity.
Expanding brackets into words proves the lower bound on the degree.
The spanning property proved using~\eqref{a:top} gives equality.

It remains to prove that \(\gamma\) minimizes length.
\creditA{Verified the spanning brackets, the adjoint equation and the word count for the two degrees of abnormality.}

\subsection{Length comparison on a single pulse}\label{a:single}
\revision{modified}{Adapted the one-pulse comparison to the new notation for excess and the explicit lift.}
For an arclength interval \(U\) of a horizontal competitor put
\begin{equation}\label{a:defect}
 \mathcal D(U)\coloneq |U|-\Delta_U t,\qquad
 B_U\coloneq\int_U\big(\ind_{\{t'<1/2\}}+|a'|^2+|c'|^2\big)\,\dd s ,
\end{equation}
where \(\Delta_U\) denotes the final value minus the initial value.
We allow the clock to reverse direction.

\begin{lemma}\label{a:single-lemma}
Consider a unit-speed horizontal curve for~\eqref{a:W} and~\eqref{a:AZ} on an interval \(U\) of length at most two.
Suppose its initial clock value is to the left of \(I_n\), its final value is to the right of \(I_n\), and it meets no other pulse interval.
If \(B_U\le256b_n\) and \(\sup_U |x|\le h_n/100\), then, for all sufficiently large \(n\),
\begin{equation}\label{a:single-ineq}
 \mathcal D(U)\ge E_n+\tfrac1{32}B_U-2h_n^{-2}|\Delta_U W-W_n^*|.
\end{equation}
\end{lemma}

\begin{proof}
We use the forms of~\eqref{a:unit}, switching signs where the radius is maximal in the central region.
On the transition region we need an exact comparison, since a fixed error, however small, would allow a shorter competitor.

\partproof{Choice of the comparison form}
Write \(p\) for the maximum of \(f=|x|\) on the portion of \(U\) where \(|T|\le7/10\).
Fix a time \(s_*\) attaining this maximum, and put \(\sigma=1\) before \(s_*\) and \(\sigma=-1\) after \(s_*\).
Use the form
\begin{equation}\label{a:form}
 \alpha\coloneq\dd t+\lambda_p\big(\dd W+\sigma\,\dd(\psi F_p(f))\big)+\delta_p(t)\,\dd t ,
\end{equation}
restricted to the free coordinates by~\eqref{a:W}.
Here and below the cutoffs for this pulse are zero off \(I_n\).
Choose a smooth cutoff \(\zeta\) equal to one on \([1/2,2]\) and supported in \((1/3,3)\).
In the transition region, for \(p\in(b/3,3b)\), set
\begin{equation}\label{a:delta}
 \delta_p(t)\coloneq\zeta(p/b)
 \left(\sqrt{1-\lambda_p^2|H_p(R)+g|^2}-1+\lambda_p V(t,R)\right).
\end{equation}
Set \(\delta_p=0\) elsewhere.
The sign in \(H_p\) is the reference sign \(\epsilon=-\sgn T\), even when \(\sigma\ne\epsilon\).
On the transition region the function \(R\) is negligible, with \(|R|<b/4\).
Thus the square root is well defined, and \(\delta_p\) and its first two \(p\)-derivatives are negligible.
Each derivative costs at most a fixed power of \(h^{-1}\) since \(b\ge h^2\).
Formula~\eqref{a:unit} gives smooth matching at the two ends of each transition, and~\eqref{a:jet} gives \(\delta_b=0\).

The primitive \(\psi F_p\) vanishes at the endpoints of \(U\) and equals \(p^3/3\) at \(s_*\).
The last term in~\eqref{a:form} is exact in \(t\).
Consequently, even with repeated crossings,
\begin{equation}\label{a:integrated}
 \int_U\alpha
 =\Delta_U t+\lambda_p(\Delta_U W-W_n^*)+M(p),\qquad
 M(p)\coloneq\lambda_p(W_n^*+2p^3/3)+\int_{I_n}\delta_p(t)\,\dd t .
\end{equation}

\partproof{The cost of clock reversals}
The coefficient of \(\dd t\) in~\eqref{a:form} is at least \(3/4\) for large \(n\).
In fact \(p,f\le h/100\), \(\lambda_p f^2\le2\cdot10^{-4}\), and
\[
 |\psi_t F_p(f)|\le C(p/L) f^2,
\]
since \(F_p(f)\le pf^2/2\).
The remaining terms follow from~\eqref{a:W} and the smallness of \(R\) on the support of \(d\).
For the unit velocity \(v=(t',\,x',\,a',\,c')\) in the free coordinates, Euclidean duality gives
\begin{align}
 1-\alpha(v)
 &=\tfrac12(1-|\alpha|^2)+\tfrac12|v-\alpha^\sharp|^2 \notag\\
 &\ge\tfrac12(1-|\alpha|^2)
   +\tfrac1{32}\big(\ind_{\{t'<1/2\}}+|a'|^2+|c'|^2\big).
 \label{a:slow}
\end{align}
It therefore suffices to show that
\begin{equation}\label{a:goal}
 M(p)+\tfrac12\int_U(1-|\alpha|^2)\,\dd s\ge E_n .
\end{equation}

\partproof{The norm outside the transition region}
For \(|T|\le7/10\) we have \(\psi=1\) and \(f\le p\).
Replacing \(hJx\) by \(h\chi Jx\) in~\eqref{a:unit} can only decrease the norm, by orthogonality to the radial derivative.
Subtracting \(\lambda_p d|x-R|^2\) from the clock coefficient increases \(1-|\alpha|^2\) by at least \(\lambda_p d|x-R|^2\), since the clock coefficient is at least \(3/4\) before and after that subtraction.
For \(|T|>7/10\), we have \(\chi=0\) and \(R=0\).
Write the clock coefficient as \(1-Q\), where
\(Q\coloneq\lambda_p((1+d)f^2-\sigma\psi_t F_p(f))\).
For large \(n\), \(\lambda_p(0.9+d)f^2\le Q\le1/4\).
The squared norm of the spatial part is at most \(\lambda_p^2p^2 f^2\), even when \(f>p\).
Thus \(2Q-Q^2-\lambda_p^2p^2 f^2\ge\lambda_p d f^2\).
We have proved, outside the transition region,
\begin{equation}\label{a:outside}
 1-|\alpha|^2\ge\lambda_p d|x-R|^2 .
\end{equation}

\partproof{The norm in the transition region}
For either sign the bound~\eqref{a:outside} still holds up to a negligible error \(\nu_n\ge0\), by~\eqref{a:unit}, since \(g,\ell,\delta_p\) are negligible there.
For \(p\in[b/2,2b]\) and \(\sigma=\epsilon\) we need the stronger estimate
\begin{equation}\label{a:sharp}
 1-|\alpha|^2\ge\tfrac12\lambda_p d|x-R|^2-\eta_n(p-b)^2
\end{equation}
with \(\eta_n\) negligible.
If \(f\ge b/4\), then \(|x-R|\ge b/8\) for large \(n\), so half the positive term absorbs \(\nu_n\) since \(d=e^{-n^2}\) and \(b\ge h^2\).

For \(f<b/4\), first omit \(d|x-R|^2\) from \(V\) in~\eqref{a:form}, and denote the resulting deficit \(1-|\alpha|^2\) by \(N_p(x)\), keeping \(t\) fixed.
By~\eqref{a:delta}, \(N_p(R)=0\) for all \(p\in[b/2,2b]\).
Moreover,
\[
 \dd_xN_b(R)
 =2\lambda_b\big(v_t(2R^{\mathsf T}+\dd_x\ell(t,R))-v_x^{\mathsf T}\dd H_b(R)\big)
 \overset{\eqref{a:jet}}{=}0 .
\]
Subtracting the identically zero deficit in~\eqref{a:unit} shows that every remaining term contains a coefficient from \(g,\ell,\delta_p\).
Up to two \(x\)-derivatives and one \(p\)-derivative preserve negligibility, because \(f<b/4\) and \(p\ge b/2\).
Taylor's formula at \(R\) and the mean value theorem in \(p\) now give
\[
 N_p(x)\ge-\nu'_n\big(|p-b|\,|x-R|+|x-R|^2\big)
\]
with \(\nu'_n\) negligible.
Restore the positive term in~\eqref{a:outside} and use
\[
 \nu'_n|p-b|\,|x-R|
 \le \tfrac14\lambda_p d|x-R|^2
       +\frac{(\nu'_n)^2}{\lambda_p d}(p-b)^2 .
\]
Since \((\lambda_p d)^{-1}\) grows at most as a fixed power of \(h^{-1}\), we obtain~\eqref{a:sharp}.

\partproof{Stationarity at the prescribed maximum}
Evaluate the form along the reference pulse, with the switch at \(t=t_n\).
For \(p=b\) it is dual to the reference velocity by~\eqref{a:profile} and~\eqref{a:jet}, so~\eqref{a:integrated} gives \(M(b)=E_n\).
We claim that \(M'(b)=0\).
For \(p\ge b\) close to \(b\), the form has norm one along that same pulse by~\eqref{a:unit} and~\eqref{a:delta}.
Away from the centre, its \(p\)-derivative at \(b\) therefore pairs to zero with the reference velocity.
For \(z\in[0,b]\) let
\[
 K(z)\coloneq\left.\partial_p(\lambda_p F_p(z))\right|_{p=b+}
 =\lambda'_b F_b(z)+\lambda_b b\big(b-\sqrt{b^2-z^2}\big),
\]
where \(\lambda'_b\) denotes the derivative in \(p\).
On either side of the centre along the pulse we have
\[
 0=\lambda'_b W'+\sigma\,\frac{\dd}{\dd s}\big(\psi K(f)\big)
     +\left.\partial_p\delta_p(t)\right|_{p=b}t'.
\]
Integrate on the two halves with a neighborhood of the centre removed.
As that neighborhood shrinks, continuity of \(K\) gives the sum of the boundary terms as
\(2K(b)=\left.\partial_p(2\lambda_p p^3/3)\right|_{p=b}\).
The other two integrals converge to the derivatives of the remaining terms of \(M\).
The sum therefore gives \(M^\prime(b)=0\) without differentiating the spatial gradient at the maximum.

\partproof{Conclusion of the comparison}
On \([b/2,2b]\) the difference between \(M(p)-E_n\) and the right-hand side of~\eqref{a:gap} has negligible second derivative by~\eqref{a:reference} and~\eqref{a:delta}.
Both the difference and its first derivative vanish at \(b\).
It follows from Taylor's formula that
\begin{equation}\label{a:peak-bound}
 M(p)-E_n\ge c_0 b h^{-2}(p-b)^2\qquad\text{for }p\in[b/2,2b]
\end{equation}
with \(c_0>0\) independent of \(n\).
For \(p\notin[b/2,2b]\), the right-hand side of~\eqref{a:gap} is at least \(c_1 b^3h^{-2}\), since \(p\le h/100\).
The lower bound absorbs the negligible errors in \(M\) and the norm estimate, since \(|U|\le2\).
For \(p\in[b/2,2b]\) with the correct sign on both transitions,~\eqref{a:sharp} and~\eqref{a:peak-bound} give~\eqref{a:goal}.

Suppose finally that \(p\in[b/2,2b]\) and that the signs disagree somewhere on a transition.
The total backward clock variation is at most \(B_U\).
If the disagreement occurs on the left, the maximum was reached before this visit, so \(T(s_*)\le-1/5+B_U/L\).
On the right one obtains \(T(s_*)\ge1/5-B_U/L\).
Since \(B_U\le256b=o(L)\), we have \(9/50\le|T(s_*)|\le7/10\) for large \(n\).
Throughout the arclength interval of radius \(b/8\) about \(s_*\), the unit speed bound gives \(f\ge3b/8\) and \(3/20\le|T|\le3/4\).
This interval lies in \(U\), since the clock crosses both ends of \(I_n\).
There \(R\) is negligible and \(d=e^{-n^2}\).
The integral of \(\lambda_p d|x-R|^2\) is at least \(c_2\lambda_p e^{-n^2}b^3\), which absorbs the negligible error on all of \(U\).
The two cases thus give~\eqref{a:goal}.
Integrating~\eqref{a:slow} and using~\eqref{a:integrated}, \eqref{a:goal} and \(\lambda_p\le2h^{-2}\) gives~\eqref{a:single-ineq}.
\end{proof}
\creditA{Adapted the exact single-pulse comparison, including the two cancellations at the reference peak, the control of repeated visits and the estimate for an incorrect sign.}

\subsection{Estimates from the endpoint conditions}\label{a:observations}
\hexrevision{modified}{Located the precedents for the two estimates at a maximum.}
\revision{modified}{Specialized the endpoint bounds to powers six and three and used the integral formula for the reference coordinate.}
Fix a horizontal competitor with the same endpoints as \(\gamma\) and length no greater than that of \(\gamma\).
Parametrize it by arclength on \([0,S]\), and write \(B\coloneq B_{[0,S]}\).
In particular, \(B\) will always refer to the whole competitor.
Since \(1-t'^2\le2(1-t')\) and \(\ind_{\{t'<1/2\}}\le2(1-t')\), we have
\begin{equation}\label{a:basic}
 B_U\le4\mathcal D(U),\qquad
 \mathcal D([0,S])\le\sum_{n\ge n_0}E_n .
\end{equation}
For large \(n_0\) we have \(S\le2\) and \(B\le1\), by~\eqref{a:reference}.
The free coordinates and \(W\) remain uniformly bounded, by unit speed and~\eqref{a:W}.

We first use the endpoint condition on \(A\).
We combine the estimate at a maximum in~\cite[Lemma~2.7]{CLN} with the argument for signed integrals in the proof of~\cite[Lemma~10.1]{WangZelenko2026}.
Put \(v\coloneq(a,\,\phi x)\) and \(S_v\coloneq\sup_{[0,S]}|v|\).
By~\eqref{a:AZ}, \(\int_0^S|v|^2t'\,\dd s=0\).
On the set where \(t'\ge1/2\), this integral controls half the integral of \(|v|^2\), and the complementary set has measure at most \(B\).
Hence
\[
 \int_0^S|v|^2\,\dd s\le3BS_v^2 .
\]
Since \(v\) vanishes at the endpoints and has a uniform Lipschitz bound, we have \(|v|\ge S_v/2\) on an interval of length at least \(c_3S_v\) about a maximum.
It follows that \(S_v\le CB\) and \(\int_0^S |v|^2\,\dd s\le CB^3\).
In particular, Cauchy--Schwarz and~\eqref{a:defect} give
\begin{equation}\label{a:ac}
 \left|\int_0^S a^5 c'\,\dd s\right|
 \le \|a\|_\infty^4\|a\|_2\|c'\|_2
 \le CB^6.
\end{equation}

We next use the endpoint condition on \(Z\).
Put \(G\coloneq\phi^6(W-W_*)\) on the gaps and zero elsewhere, and write \(S_G\coloneq\sup_{[0,S]}|G|\).
On the support of \(\phi\), we have \(W'=-|x|^2t'\).
Differentiation and the bound on \(S_v\) yield
\[
 |G'|\le C|G|^{5/6}|W-W_*|^{1/6}+\phi^4|\phi x|^2
 \le C\big(|G|^{5/6}+B^2\big).
\]
Splitting the integral of \(G^2t'\) as for \(A\), we obtain
\begin{equation}\label{a:observation-bound}
 \int_0^S G^2\,\dd s
 \overset{\eqref{a:AZ},\,\eqref{a:ac}}{\le}
 C\big(B^6+BS_G^2\big).
\end{equation}
If \(S_G^2\le B^5\), the right-hand side is at most \(CB^6\).
Otherwise \(S_G>0\), and the derivative bound, applied between a maximum of \(|G|\) and the level \(S_G/2\), gives
\[
 \frac{c_4 S_G^3}{S_G^{5/6}+B^2}
 \le\int_0^S G^2\,\dd s\le C B S_G^2.
\]
Thus \(S_G\le CB(S_G^{5/6}+B^2)\).
Depending on which summand is larger, \(S_G\le CB^6\) or \(S_G\le CB^3\).
Either bound gives \(BS_G^2\le CB^7\le CB^6\), since \(B\le1\).
We conclude from~\eqref{a:observation-bound} that
\begin{equation}\label{a:global-G}
 \int_0^S G^2\,\dd s\le CB^6.
\end{equation}

Consider the first time the clock reaches the right endpoint of the middle third of \(G_n\), and the last time before then when it reaches the left endpoint of that third.
Between those times the clock stays in that third, where \(\phi=e^{-n^2}\).
The intervening arclength is at least \(5t_n/48\), by \(|t'|\le1\).
These passages are ordered, since reaching a higher gap requires crossing the lower ones.
Averaging~\eqref{a:global-G} on each passage gives times \(s_n\) with \(s_{n+1}<s_n\) such that
\begin{equation}\label{a:sample}
 |W(s_n)-w_n|\le C e^{6n^2}2^{n/2}B^3
 \le e^{7n^2}B^3 .
\end{equation}
The last bound holds for large \(n_0\), uniformly over the competitors.
\creditA{Derived the two endpoint estimates and chose ordered observation times without assuming monotonicity of the competitor's clock.}

\subsection{Minimality of the prescribed curve}\label{a:minimality}
\revision{modified}{Used the explicit decay of the amplitudes and shortened the estimate for the maximum radius using Young's inequality.}
Set \(s_{n_0-1}\coloneq S\), \(U_n\coloneq[s_n,s_{n-1}]\) and
\(\mathcal D_{\ge n}\coloneq \mathcal D([0,s_{n-1}])\).
The last interval includes any part of the competitor before all the chosen passages.
We show inductively that
\begin{equation}\label{a:induction}
 \mathcal D_{\ge n}+B\le256 b_n\qquad(n\in\{n_0,n_0+1,\ldots\}).
\end{equation}
By~\eqref{a:scales} and~\eqref{a:conditions}, \(b_{n+1}/b_n\to0\).
Choose \(n_0\) large enough that, for every \(n\in\{n_0,n_0+1,\ldots\}\),
\begin{equation}\label{a:uniform}
 \sum_{j\ge n}E_j\le3b_n,\qquad
 256^2 e^{7n^2} h_n^{-2} b_n^2\le 1/512,\qquad
 h_n/L_n\le1/5 .
\end{equation}
These choices are possible by~\eqref{a:reference} and~\eqref{a:conditions}.
For \(n=n_0\),~\eqref{a:basic} gives \(\mathcal D_{\ge n_0}+B\le15b_{n_0}\).

Assume~\eqref{a:induction} at \(n\) and use the abbreviations \(h,b,L\) for this pulse.
The backward clock variation is at most \(B\le256b\le h\).
The chosen point in \(G_n\) is separated from each neighboring pulse interval by at least \(5t_n/48\), and in \(G_{n-1}\) the separation is twice as large.
Consequently \(U_n\) crosses \(I_n\) and cannot meet another pulse interval.
When \(n=n_0\) there is no further pulse to the right.
Since \(w_{n-1}-w_n=W_n^*\), with \(w_{n_0-1}\) understood as the prescribed terminal value, we have
\begin{equation}
 |\Delta_{U_n}W-W_n^*|
 \overset{\eqref{a:sample}}{\le} 2e^{7n^2}B^3
 \overset{\eqref{a:induction},\,\eqref{a:uniform}}{\le} h^2 b .
 \label{a:increment}
\end{equation}

\partproof{Bounding the radius before applying Lemma~\ref{a:single-lemma}}
Write \(I\coloneq\int_{U_n} f^2\,\dd s\) and \(P\coloneq\sup_{U_n} f\).
We have \(|U_n|\ge2L\) and
\(\int_{U_n}|x'|^2\,\dd s\le2\mathcal D(U_n)\le512b\).
Starting at a point where \(f^2\) is at most its average and integrating \((f^2)'=2\langle x,x'\rangle\) gives
\begin{equation}\label{a:radius}
 P^2\le I/(2L)+2\sqrt{512 b I}\le I/(2L)+46\sqrt{bI}.
\end{equation}
By~\eqref{a:reference} and~\eqref{a:increment}, \(|\Delta_{U_n}W|\le3h^2b\).
In~\eqref{a:W} the terms \(g\) and \(V-(1+d)f^2\) are negligible for bounded \(x\), since \(R\) is negligible wherever \(d\ne0\).
Their integrated contribution has absolute value at most \(h^2b\) for large \(n\).
The term containing \(Jx\) contributes at most \(h\sqrt{512 b I}\) by Cauchy--Schwarz.
Splitting the integral at \(t'=1/2\) and using \(0\le d\le1\), we obtain
\begin{align*}
 \tfrac12 I-\tfrac52 BP^2
 &\le \int_{U_n}(1+d)f^2 t'\,\dd s
 \overset{\eqref{a:W}}{\le} 23h\sqrt{bI}+4h^2b .
\end{align*}
Substituting~\eqref{a:radius} and using \(B\le256b\), \(b=o(h)\) and \(h=o(L)\), we obtain
\[
 \tfrac12 I\le \frac{5B}{4L}I+C h\sqrt{bI}+4h^2b.
\]
For large \(n\), the coefficient \(5B/(4L)\) is at most \(1/8\).
Young's inequality gives \(C h\sqrt{bI}\le I/8+C' h^2b\), whence \(I\le C''h^2b\).
Consequently
\[
 P^2\overset{\eqref{a:radius}}{\le} C(h^2b/L+hb)=o(h^2).
\]
Increasing \(n_0\) once for all gives \(P\le h/100\) uniformly over the competitors.

\partproof{Passing from \(n\) to \(n+1\)}
All hypotheses of Lemma~\ref{a:single-lemma} now hold.
Keeping the first bound in~\eqref{a:increment} yields
\begin{equation}\label{a:one-n}
 \mathcal D(U_n)\ge E_n+\tfrac1{32}B_{U_n}-4e^{7n^2}h_n^{-2}B^3 .
\end{equation}
Add~\eqref{a:one-n} for the indices \(n_0,\ldots,n\) and subtract the corresponding reference excesses from the total length bound~\eqref{a:basic}.
Since the consecutive coefficients \(e^{7j^2}h_j^{-2}\) grow by at least a factor of two,
\begin{align}
 \mathcal D_{\ge n+1}+\tfrac1{32}\sum_{j=n_0}^n B_{U_j}
 &\le\sum_{j>n}E_j+8e^{7n^2}h_n^{-2}B^3 \notag\\
 &\overset{\eqref{a:induction},\,\eqref{a:uniform}}{\le}3b_{n+1}+B/64 .
 \label{a:absorb}
\end{align}
By~\eqref{a:basic}, the part of \(B\) on \([0,s_n]\) is at most \(4\mathcal D_{\ge n+1}\).
Hence the left-hand side of~\eqref{a:absorb} is at least \((\mathcal D_{\ge n+1}+B)/32\).
We obtain \(\mathcal D_{\ge n+1}+B\le192b_{n+1}\), proving~\eqref{a:induction} at the next index.

Letting \(n\to\infty\) in~\eqref{a:induction} gives \(B=0\).
Now~\eqref{a:one-n} gives \(\mathcal D(U_j)\ge E_j\) for every \(j\in\{n_0,n_0+1,\ldots\}\).
The excess on the rest of the competitor is nonnegative.
Summing and adding the common clock displacement proves that the competitor is no shorter than \(\gamma\).
The remaining assertions of Proposition~\ref{a:family} follow from~\eqref{a:profile},~\eqref{a:reference} and~\eqref{eq:curve}.\hfill\(\square\)
\creditA{Reworked the induction for both degrees, keeping the full backward-motion term and verifying the uniform bound on the planar coordinate before the local length comparison.}

\clearpage
\section{Degree six and interior nondifferentiability}\label{sec:intro}
\subsection{Two cubic moments}\label{sub:plan}
\hexrevision{modified}{Identified the rescaling of the Engel geodesic, the flat Martinet moment and the earlier unpublished construction with nested intervals.}
\revision{modified}{Introduced the independent example of interior nondifferentiability and stated the two model measurements in the common notation.}
The construction for Theorem~\ref{thm:result} uses a limit of minimizers and finitely many polynomial equations.
The ambient dimension is very large.
We use new coordinates and scales throughout Sections~\ref{sec:intro}--\ref{sec:last}.

Write the four coordinates of the auxiliary path as $(t,z,x)$ with $x\in\R^2$.
The clock $t$ determines where to take averages.
The coordinate $z$ has positive drift and enters the moments.
Keeping \(t\) and \(z\) separate will allow us to change the clock without changing the polynomial one-forms in the primitives.

On a straight comparison arc let the velocities in $(t,z,X,B)$ be $(b,\gamma,a,0)$ with $a,\gamma>0$ and $b^2+\gamma^2+a^2=1$.
In the plane, \(X\) is the coordinate along the line and \(B\) the signed distance from it.
For a scale \(h>0\) and a centre \(s_*\), the \emph{Euler kink} is given by
\begin{equation}\label{eq:model}
 \begin{gathered}
 u\coloneq a(s-s_*)/h,\qquad g(u)\coloneq\sech(2au),\qquad Y\coloneq aB=\delta h g(u),\\
 X'=a(1-2g^2),\qquad t'=b,\qquad z'=\gamma ,
 \end{gathered}
\end{equation}
where $\delta=\pm1$.
The curve in~\eqref{eq:model} has unit speed since $B'=-2\delta a g\tanh(2au)$.
At the centre the planar velocity is reversed.
The planar coordinates come from the Engel geodesic of Hakavuori and Le Donne~\cite[Lemma~7.16]{HL}.
In their notation,
\[
  \big(X(s)-X(s_*),\,B(s)\big)
  =\frac{h}{2a}\big(-\beta_2(2au),\,\delta\beta_1(2au)\big),
  \qquad
  \beta_1(v)=2\sech v,\quad \beta_2(v)=2\tanh v-v .
\]
For the infinite cut time of the corresponding Engel extremals see Ardentov and Sachkov~\cite[Corollary~5.2]{AS}.

For a prescribed longitudinal value $z_c$ the two moments on the entire line are
\begin{align}
 \int aY^2\,\dd X&=-h^3/3,\notag\\
 \int (z-z_c)Y\big(\dd X-(a/\gamma)\dd z\big)
 &=-2\delta h^2(z(s_*)-z_c)\int_\R g^3\,\dd u .\label{eq:modelmom}
\end{align}
For~\eqref{eq:modelmom}, substitute \(\dd s=(h/a)\,\dd u\) and use \(\int_{\R} g^2=1/a\), \(\int_{\R}g^4=2/(3a)\) and \(\int_{\R}u g^3=0\).
The first moment is \(a^3\int B^2\,\dd X\), a multiple of the vertical displacement in the flat Martinet structure \(\dd z_{\mathrm M}=\tfrac12 B^2\,\dd X\) studied by Agrachev, Bonnard, Chyba and Kupka~\cite[p.~377]{ABCK}.
The subtraction in the second moment confines the longitudinal factor to the region of the reversal.
The first moment fixes the scale \(h\), and the vanishing of the second fixes \(z(s_*)=z_c\).
Neither the time of the reversal nor the point at which a competitor crosses \(t=0\) is prescribed.
\creditB{Derived the cubic moments of the model and distinguished the role of the longitudinal coordinate from that of the clock.}

\subsection{How the length comparison works}\label{sub:strategy}
\hexrevision{modified}{Credited the earlier two-sided construction for the nested insertions and the paired encoding.}
\revision{modified}{Separated the variational, realization and comparison arguments. Renamed the large scale exponent to distinguish it from the degree.}
We adapt the nested insertions and the encoding of coefficients at pairs of scales from the first author's unpublished notes~\cite[\S\S5--7]{InteriorNotes}.
Here the second moment uses the separate coordinate \(z\), and the additional directions in~\eqref{eq:frame6} allow us to keep the step at most seven.

\noindent\emph{The auxiliary minimizer.}
Proposition~\ref{iv:main} imposes the two moments successively at scales \(h_n=S_n^\Lambda\), where \(S_n\downarrow0\) and \(\Lambda=10^{10}\).
At stage \(n\) we minimize a length functional with penalties for errors at scales \(j,\ldots,n\).
The second moment places the centre of each reversal within \(o(h_n)\) of the clock crossing.
Each reversal changes the sign of the next average of the first planar velocity component.
From stage \(n\) onwards the minimum increases by at most \(4h_n\).

\noindent\emph{The horizontal equations.}
Sections~\ref{sec:realize} and~\ref{sec:digits} encode the infinitely many equations in finitely many endpoint conditions.
For each integral coordinate \(W_i\) we prescribe \(\dd W_i=\omega_i+\mathfrak a^6\,\dd c_i\).
The added term gives a bracket of length seven and allows a competitor to change the integral of \(\omega_i\).
The condition \(\int\mathfrak a^2\,\dd t=0\) and the length spent in the extra directions bound the resulting errors.
Lemma~\ref{lem:weak6} gives an error of order \(\BB^{7/2}\) for a weighted integral, where \(\BB\) measures the length lost in projecting a competitor.

\noindent\emph{Minimality.}
Section~\ref{sec:last} compares a projected shortcut with the auxiliary minima.
At the first index \(n\) where its error exceeds \(\BB S_n\), the bound \(4h_n\) forces \(\BB\le C h_n\).
The penalties divide the cubic moments by \(h_n^2\), so the error at that index is at most
\[
 C S_n^{-2\cdot10^6}\BB^{7/2}/h_n^2
 \ \le\ C'\BB S_n^{\Lambda/2-2\cdot10^6}\ \le\ \BB S_n ,
\]
a contradiction.
\creditB{Explained the comparison of the minima, the power needed for the cubic moments and the role of the length-seven brackets.}

\section{A variational construction across the join}\label{iv:sec}
\subsection{The auxiliary problem}\label{iv:problem}
\hexrevision{modified}{Credited the use of two normalized averages and integration by parts to Wang and Zelenko.}
\revision{modified}{Specified the scale convention and the relation of the cubic moments to the preliminary model.}
We insert reversals on nested intervals around the crossing of \(t=0\).
Both moments in~\eqref{eq:modelmom} scale as the cube of length when all coordinates and the centre are rescaled together.
To locate the excursion we will improve the error in the length comparison to $O(h^2 S^{-1/2})$ for an excursion of size $h=S^\Lambda$.
The error $O(hS^\delta)$ with a small $\delta>0$ would be insufficient here.

Fix \(\Lambda\in\{10^{10},10^{10}+4,10^{10}+8,\ldots\}\).
Set $m\coloneq16\Lambda$ and choose a sufficiently large integer $P$ depending on $\Lambda$.
Fix \(j\in\N\) and, for \(n\in\{j,j+1,\ldots\}\), put
\[
 X_{n+1}\coloneq P X_n,\quad S_n\coloneq 2^{-X_n},\quad R_n\coloneq S_n^{1/4},
 \quad h_n\coloneq S_n^\Lambda,\quad T\coloneq16R_j ,
\]
with $X_j$ a sufficiently large multiple of four.
For a fixed $n$ omit its subscript when unambiguous.
Constants are uniform over the scales.
Any prescribed finite list of losses by powers of $S_{n-1}^{-1}$ can be bounded by $S_n^{-1/100}$ by increasing $P$.
We use this convention after taking all fixed finite products and derivatives at each step.
For $L>0$ the sum of $S_i^{-L}$ over $i\in\{j,\ldots,n-1\}$ is at most $2 S_{n-1}^{-L}$ for large $X_j$.

The densities below are nonnegative $C^3$ probability densities obtained by rescaling fixed functions.
Use $g_n$ on $[S,2S]$, $k_n$ supported in $(3S,4S)$ and $f_{n,l}$ for $l\in\{0,\ldots,m\}$ with supports in ordered disjoint compact intervals in $(R/8,R/3)$.
Assume that
\begin{equation}\label{iv:weight}
 w_n(t)\coloneq\int_{|t|}^{\infty}g_n(v)\,\dd v=W_n(t)^2,\quad
 W_n\ge0,\quad W_n\in C^1,\quad |W_n'|\le C W_n^{3/4}/S .
\end{equation}
All averages are signed, with every visit included.
For a density $f$ and a function $H$ on the path, write
\[
 [H]_{f,\pm}\coloneq\int f(\pm t)H\,\dd t.
\]

Let $N(0)\coloneq0$ and $N(v)\coloneq|v|(1-\eps\phi(v_t/|v|))$ for $v\ne0$, where $\phi$ is smooth with values in $[0,1]$, one on $[-1,.75]$ and zero on $[.85,1]$.
Choose $\eps>0$ small enough that $.99|v|\le N(v)\le |v|$ and $N^2/2$ is uniformly strongly convex with Lipschitz gradient.
These statements follow from the bounds on the Hessian on the unit sphere by homogeneity and integration over line segments, splitting at zero if needed.
The gauge $N$ is convex.
For a unit vector $\xi$ with $\xi_t\ge .95$ and any $v$ with $N(v)=1$, strong convexity applied at $\xi$ gives $1-\xi\cdot v\ge c_1|v-\xi|^2$ with a uniform $c_1>0$.

An \emph{admissible pair} consists of an absolutely continuous path $c=(t,\,z,\,x)$, $x=(x_1,\,x_2)$, starting at $(-T,0,0,0)$, ending on $t=T$, of $N$-length at most $4T$, and a vector $\zeta$ of constants.
Use $N$-arclength $s$ measured from any crossing of $t=0$, with interval $[-L_-,L_+]$.
Both \(L_-\) and \(L_+\) are at least $.99T$.
Write $q_0=(z,\,x)$.
Let $\Psi$ list the forms
\[
 q_0^\alpha\,\dd q_{0,i},\qquad |\alpha|\le8m+4,\quad i\in\{1,2,3\},
\]
with nonnegative integer multi-indices.
The vector $\zeta$ has as many entries as $\Psi$, and
$F(s)\coloneq\zeta+\int_{-L_-}^s\Psi$.
Take $\beta=a_0=1/16$, and put
\[
 b_0\coloneq\sqrt{1-\beta^2-a_0^2},\qquad
 e_n\coloneq(b_0,\,\beta,\,(-1)^{n-j}a_0,\,0).
\]

At scale $n$ we select rows $l_{n,b}$ for $b\in\{1,2\}$ and targets $a_{n,b,\pm}\in\R$, $d_n\in\R$, $d_{n,l}\in\R^3$, the last vector indexed by $l\in\{0,\ldots,m\}$.
Only $d_{n,l}$ is vector-valued among the targets.
All entries of the rows and targets belong to $S^{100\Lambda}\mathbb Z\cap[-S^{-1/10},S^{-1/10}]$.
Define the error vector by its components
\begin{equation}\label{iv:data}
 \begin{aligned}
 &h^{-2}\big([l_{n,b}F]_{g_n,\pm}-a_{n,b,\pm}\big),\\
 &[z]_{k_n,+}-d_n,\qquad [q_0]_{f_{n,l},+}-d_{n,l}.
 \end{aligned}
\end{equation}
Write $E_n(c,\zeta)$ for the sum of their absolute values, counting scalar components separately.
By integration by parts,
\begin{equation}\label{iv:diff}
 [lF]_{g_n,+}-[lF]_{g_n,-}=\int w_n(t)l\Psi .
\end{equation}
Indeed, with $m_\pm(t)=\int_t^\infty g_n(\pm v)\,\dd v$, the two averages equal $l\zeta+\int m_\pm(t)l\Psi$ and $m_+-m_-=w_n$.
Compare the difference of two averages in Wang and Zelenko~\cite[(10.5) and (10.8)]{WangZelenko2026}.
In~\eqref{iv:diff} we take the averages on opposite sides of \(t=0\).

Fix a weight $A_0\ge100$ to be chosen below.
Define
\begin{align}
 \LL_{j-1}(c,\zeta)&\coloneq \int N(\dd c)-\beta z_{\rm end}-a_0 x_{1,\rm end}+|\zeta|^2,\notag\\
 \LL_n&\coloneq\LL_{j-1}+A_0\sum_{i=j}^n E_i,\qquad
 \mu_n\coloneq\inf\LL_n,\qquad
 \LL_\infty\coloneq\sup_n\LL_n,\quad \mu\coloneq\sup_n\mu_n.\label{iv:cost}
\end{align}
The line of velocity $e_j$ with $\zeta=0$ realizes $\mu_{j-1}=2b_0T$ by the support inequality.

\begin{proposition}\label{iv:main}
For sufficiently large $P$, a suitable fixed $A_0$ and sufficiently large $X_j$, the data in~\eqref{iv:data} can be chosen with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item\label{iv:tail} For every $n\in\{j,j+1,\ldots\}$ one has $\mu-\mu_{n-1}\le4h_n$ and $\mu<2.2T$.
 \item\label{iv:min} There is an admissible minimizing pair $(c_*,\zeta_*)$ for $\LL_\infty$, with value $\mu$, such that all $E_n(c_*,\zeta_*)=0$.
 In $N$-arclength it has $t'\ge .90$ and $|c_*'|=1$ almost everywhere.
 \item\label{iv:sing} The first planar coordinate of $c_*$ has neither a right nor a left derivative at arclength zero, where the clock vanishes.
\end{enumerate}
\end{proposition}
For any fixed data the finite minima are attained, and if $\mu$ is finite the infinite minimum is attained with value $\mu$.
Indeed, use parametrizations on a common unit interval with $N(c')\le4T$.
On bounded sublevels $\zeta$ is bounded.
Use Arzel\`a--Ascoli, weak star compactness of the velocities and lower semicontinuity of the convex length.
The primitives converge uniformly by convergence of their coefficients and weak star convergence against interval indicators, followed by equicontinuity.
The same argument gives convergence of every fixed average.
For the infinite problem take a limit of finite minimizers and bound each fixed partial cost by $\mu$.
In all the estimates below, $\LL_i\le2.2T+5h_j$ implies length less than $3T$ and $|\zeta|\le1$ for large $X_j$, by the bound on the endpoint reward.
The strict length bound allows small replacements.
\creditB{Defined the two cubic measurements, the longitudinal coordinate and the three kinds of observation intervals, adapting the variational setup of the earlier interior construction.}

\subsection{A conditional estimate for the centre}\label{ic:lemma}
\revision{modified}{Adapted the centre estimate and corrected the claim about a plateau at the maximum. The proof bounds its rescaled length and allows short plateaus.}
All the constants in the hypotheses of Lemma~\ref{ic:main} are fixed as $S\downarrow0$.
The letter $C$ can increase at successive occurrences.
The lemma permits clock reversals.
It separates the required comparison with the old curve from the proof that the new excursion is centred.
The coordinate $z$ supplies the time factor of the second moment while keeping both one-forms independent of the clock coordinate $t$.

\begin{lemma}\label{ic:main}
Fix \(\Lambda\in\{100,101,\ldots\}\) and \(S\in(0,1)\).
Set $h\coloneq S^\Lambda$, $R\coloneq S^{1/4}$ and $I\coloneq[-R,R]$.
Suppose that $c=(t,\,z,\,x)\colon I\to\R^2\times\R^2$ is absolutely continuous with $t(0)=0$, $v=c'$, $|v|\le 1.02$ and
\[
 1-\xi\cdot v\ \ge\ c_1|v-\xi|^2
 \quad\text{a.e.\ for every unit vector $\xi$ with $\xi_t\ge .95$,}
 \qquad c_1>0 .
\]
Write $p=(b,\,\gamma,\,ae)$ for a continuous field of unit vectors on $I$, where $e$ is a planar unit vector, $b\ge .97$, $\gamma\in[1/32,1/8]$, $a\in[1/32,1/8]$, and let $f$ be the counterclockwise rotation of $e$ by $\pi/2$.
Suppose that $\operatorname{Lip}(p)\le C S^{-1/100}$.
Put
\[
 E\coloneq\int_I(1-p\cdot v),\qquad L\coloneq\int_I |v-p|,
 \qquad J\coloneq \{s\in I:|t(s)|\le 2S\}.
\]
Let $W\colon\R\to[0,1]$ be $C^1$, equal to one on $[-S,S]$, supported in $[-2S,2S]$ and satisfying $|W'|\le C W^{3/4}/S$.
In expressions on $I$ evaluate $W$ at $t(s)$.

Suppose that $Y$ is absolutely continuous on $I$, that $A$, $B_0$ and a planar vector $T$ are measurable on $J$, and that
\[
 A,\,B_0\in[1/64,1/4],
 \qquad \dot X\coloneq T\cdot x'.
\]
Define $q\coloneq WY$ and $U\coloneq z-z_c$ for a constant $z_c\in\R$, and put
\begin{align}
 M_1&\coloneq\int_J A q^2\dot X\,\dd s, &
 M_2&\coloneq\int_J W^2 UY\big(\dot X-(A/B_0)z'\big)\,\dd s,\label{ic:meas}\\
 P&\coloneq P_0+h^{-2}\big(|M_1+h^3/3|+|M_2|\big),\qquad P_0\ge0 .
 \label{ic:pen}
\end{align}
Assume that for some $\epsilon\ge0$, almost everywhere on $J$,
\begin{align}
 |Y|&\le C,\qquad |T-e|+|A-a|+|B_0-\gamma|\le\epsilon,\notag\\
 |Y'-a f\cdot x'|&\le C\big(\epsilon+S^{-1/100}|Y|\big),\qquad
 \epsilon\le C\big((L+P)/R+h^2\big).\label{ic:fit}\\
 |U(0)|&\le C\left(P+S\epsilon+\sqrt S\,\|(t'-b,\,z'-\gamma)\|_{L^2(I)}+h^2\right).\label{ic:anchor}
\end{align}
Finally, assume the following comparison, for a constant $A_0\ge 100$,
\begin{equation}\label{ic:budget}
 E+A_0 P\le 2h+C h^2 S^{-1/2}+C S^{-1/100}L^2 .
\end{equation}
Let $s_*$ be any point where $|q|$ attains its maximum.
Then, for $S$ small enough,
\begin{enumerate}[label=\textup{(\roman*)}]
 \item\label{ic:i} $P\le C h^2 S^{-1/2}$ and $|\max |q|-h|\le C h^{3/2}S^{-1/4}$.
 \item\label{ic:ii} $|s_*|\le C h S^{1/1000}$.
 \item\label{ic:iii} For $\ell\coloneq h S^{1/5000}$ one has
 \[
 \frac1{2\ell}\int_{-\ell}^{\ell}
 \big|v-(b(0),\,\gamma(0),\,-a(0)e(0))\big|^2\,\dd s\le C S^{1/5000}.
 \]
\item\label{ic:iv} $\int_I |v-K|^2\le C h^2 S^{-1/2}$ with $K$ as in~\eqref{ic:K} below.
For each fixed $C_4>0$, uniformly on $|\tau_0|\le C_4$, where $\tau_0=(s-s_*)a(0)/h$,
\[
 Y/h=\delta\sech(2a(0)\tau_0)+o(1),
 \qquad
 U/h=(\gamma(0)/a(0))\tau_0+o(1)
\]
for a sign $\delta$ depending on the curve.
\end{enumerate}
\end{lemma}

\begin{proof}
We first get the profile up to translation with a coarse error.
Then we estimate the error where the height is small.
The small-height estimate improves the comparison enough to use~\eqref{ic:meas} on the whole support of $W$.

\medskip\noindent\textit{Part~\ref{ic:i}. Preliminary bounds.}
By the support inequality and Cauchy--Schwarz, $L^2\le 2RE/c_1$.
Absorbing the last term of~\eqref{ic:budget} gives
\begin{equation}\label{ic:rough}
 E+A_0P\le 2h+O(h S^{1/5}),\qquad
 \epsilon\le C\sqrt{h/R},\qquad
 |t(s)-\textstyle\int_0^s b|\le C\sqrt{Rh}.
\end{equation}
Consequently $J\subset[-3S,3S]$, $q(\pm R)=0$, and $-M_1\ge h^3/4$.
Let $M\coloneq\max|q|>0$.
Since $T\cdot (ae)\ge 1/64$ on $J$, the measure of $\{\dot X<0\}\cap J$ is $O(h)$ by the support inequality.
Thus $h^3/4\le C h M^2$.
Using $M_1<0$ and $\dot X\ge 1/64-2|v-p|$ gives
\[
 c\int_I q^2\le C M\|q\|_2 \|v-p\|_2,\qquad
 r\coloneq |q|/M,\qquad \int_I r^2\le C h,
\]
where $c>0$ is an absolute constant.

Put $H(r)\coloneq 2r\sqrt{1-r^2}$.
At a zero of the argument set $\sgn(0)=0$.
Use the comparison vector
\begin{align}
 K&\coloneq\big(b,\,\gamma,\,a(1-2r^2)e+a\lambda H(r)f\big),\quad
 \lambda\coloneq-\sgn(s-s_*)\sgn(q)W,\notag\\
 G&\coloneq\int_I(1-K\cdot v),\qquad
 d\coloneq |v-K|+\sqrt{1-W^2}\,H(r).\label{ic:K}
\end{align}
The vectors obtained by replacing $\lambda$ by $\pm1$ are unit vectors.
Their convex combination with coefficients $(1\pm\lambda)/2$ equals $K$.
The support inequality and the identity for the variance of this combination give
\begin{equation}\label{ic:variance}
 c_1\int_I\big(|v-K|^2+a^2(1-W^2)H(r)^2\big)\le G,
 \qquad \|d\|_2^2\le C G .
\end{equation}

We claim the identity with an error
\begin{align}
 E&=G-\frac{2M_1}{M^2}+\frac43M+\mathcal R,\label{ic:balance}\\
 |\mathcal R|&\le C\left(h\epsilon+\epsilon\int_I r
      + S^{-1/100}Mh+\int_J r|W'(t)|\,|Y|\right).\label{ic:error}
\end{align}
The longitudinal part of $\int_I(K-p)\cdot v$ differs from $-2M_1/M^2$ by at most $C\epsilon\int_I r^2$.
For the normal part use
$q'=W Y'+W'(t)t'Y$ and~\eqref{ic:fit}.
The main term is
\[
 -M\int_I\sgn(s-s_*)H(r)r'\,\dd s
 =2M\int_0^1 H(\tau_0)\,\dd \tau_0=4M/3.
\]
The remaining terms satisfy~\eqref{ic:error} since $H(r)\le2r$ and $W|Y|=Mr$.

Before estimating $\mathcal R$ sharply, split the last integral of~\eqref{ic:error} at $W=h^2$.
On $W\ge h^2$ the quotient $|W'|/W$ is at most $C h^{-1/2}/S$.
On the remaining set use $|Y|\le C$.
By $|J|\le6S$,
\begin{equation}\label{ic:cutrough}
 \int_J r|W'|\,|Y|\le C M\sqrt h/S+C h^{3/2}.
\end{equation}
The other terms of~\eqref{ic:error} are at most $C(h\sqrt{S/R}+ S^{-1/100}Mh)$ by~\eqref{ic:rough}.
Since $M_1<0$, equations~\eqref{ic:rough} and~\eqref{ic:balance} imply $M=O(h)$ by absorption.
Now $\mathcal R=O(hS^{1/5})$.
In particular $2(-M_1)/M^2\le3h$, whence $M^2\ge h^2/6$.
Using~\eqref{ic:pen} in~\eqref{ic:balance} therefore costs at most $12P$.
The identity
\[
 \frac43 M+\frac{2h^3}{3M^2}-2h
 =\frac{2(M-h)^2(2M+h)}{3M^2}
\]
gives
\begin{equation}\label{ic:first}
 G+P+(M-h)^2/h\le C h S^{1/5}.
\end{equation}

\medskip\noindent\textit{Part~\ref{ic:i}. The shape up to translation.}
Write $\alpha\coloneq a(0)$, $\gamma_*\coloneq \gamma(0)$ and
$\tau_0\coloneq (s-s_*)\alpha/h$.
We show that
\begin{equation}\label{ic:shape}
 \sup_I|r-g(\tau_0)|\le C S^{1/50},\qquad
 g(\tau_0)\coloneq\sech(2\alpha \tau_0),\qquad
 \int_I r^2\,\dd s\le h/\alpha^2+C h S^{1/10}.
\end{equation}
To bound the integral, observe that
\[
 (K-p)\cdot K=2a^2r^2-a^2(1-W^2)H(r)^2,\qquad
 |K-p|\le 2a r .
\]
Replacing the last factor $K$ in the scalar product by $v$ costs $O(\sqrt{hG})$ in the integral by~\eqref{ic:variance}.
Moreover $\int_I(K-p)\cdot v=E-G$ and $|a-\alpha|\le C S^{99/100}$ on $J$.
These observations give the last inequality of~\eqref{ic:shape}.

On either side of $s_*$ denote the derivative in the outward direction by $\partial_{\rm out}$.
By differentiating $q$ as in~\eqref{ic:balance} and using~\eqref{ic:K} we obtain
\begin{equation}\label{ic:ode}
 |M\partial_{\rm out}r+a^2H(r)|
 \le C\left(d+\epsilon{\bf1}_J+ S^{-1/100}Mr+|W'(t)|\,|Y|\right)
\end{equation}
almost everywhere, where the last product is extended by zero off $J$.
Here replacing $W^2 H(r)$ by $H(r)$ costs at most $d$.
At zeros of $q$ its derivative vanishes almost everywhere.
The same split as in~\eqref{ic:cutrough} gives
\begin{equation}\label{ic:cutpoint}
 |W'(t)|\,|Y|\le C(\sqrt h\,r/S+h^{3/2}{\bf1}_J/S).
\end{equation}
By~\eqref{ic:rough},~\eqref{ic:first} and~\eqref{ic:variance}, the right hand side of~\eqref{ic:ode} has $L^2(\dd s)$ norm at most $C\sqrt h\,S^{1/10}$.
On either half let $\tau\coloneq |\tau_0|$.
Since $M/h=1+O(S^{1/10})$, the rescaled error satisfies
\[
 \left\|\frac{\dd r}{\dd\tau}+\alpha H(r)\right\|_{L^2(\dd\tau)}
 \le C S^{1/10},\qquad
 \int r^2\,\dd \tau_0\le 1/\alpha+C S^{1/10},
\]
where the last integral includes both halves.

We next show that the rescaled length of any interval on which the radius stays at its maximum tends to zero as $S\downarrow0$.
Set $\beta_{\rm cut}\coloneq S^{1/10}$,
$u\coloneq\sqrt{1-r^2}$,
$Z\coloneq\max\{\sqrt{\beta_{\rm cut}},\,u\}$ and
$F(\tau)\coloneq 2\alpha\int_0^\tau r^2$.
On each subinterval $[l,m]$ one has
\[
 Z(m)-Z(l)\le F(m)-F(l)+C\sqrt{\beta_{\rm cut}} .
\]
In fact where $u>\sqrt{\beta_{\rm cut}}$, differentiation gives
$Z'=2\alpha r^2-(r/u)(r'+\alpha H(r))$ in the variable $\tau$.
Cauchy--Schwarz bounds the integral of the error by $C\sqrt{\beta_{\rm cut}}$.
Elsewhere $Z'=0$ almost everywhere.
Since the endpoint values of $r$ are $1$ and $0$, each terminal $F$ is at least $1-C\sqrt{\beta_{\rm cut}}$.
Their sum is at most $2+C\beta_{\rm cut}$, so both equal $1+O(\sqrt{\beta_{\rm cut}})$.
Applying the subinterval bound before and after any given time gives $|F-u|\le C\sqrt{\beta_{\rm cut}}$.
On any subinterval $[l,m]$ of either half where $r=1$, we therefore have $2\alpha(m-l)=F(m)-F(l)\le C S^{1/20}$, since $u=0$ there.
For $f_0(\tau)\coloneq\tanh(2\alpha\tau)$,
\[
 (F-f_0)'+2\alpha(u+f_0)(F-f_0)=2\alpha(u+f_0)(F-u).
\]
The initial difference is zero and the coefficient is nonnegative.
The integrating factor gives $|F-f_0|\le\sup |F-u|$.
Taking square roots in the resulting bound for $|r^2-g^2|$ proves~\eqref{ic:shape}.

\medskip\noindent\textit{Part~\ref{ic:i}. Locating the excursion in the plateau.}
For any sufficiently large fixed $C_2$, put
\[
 \mathcal D\coloneq\{|\tau_0|\le C_2|\log h|\}\cap I,\qquad U_*\coloneq U(s_*).
\]
In set notation we identify $\tau_0$ with its corresponding parameter in $I$.
This part of the curve stays away from the endpoints of $I$ by~\eqref{ic:rough}.
On a fixed subinterval of $\mathcal D$ on which $1/3\le g\le 2/3$, equations~\eqref{ic:variance},~\eqref{ic:first} and~\eqref{ic:shape} give a point with $1-W^2\le C S^{1/5}$.
Since $|W'|\le C/S$ and $|t'|\le 1.02$, the same bound with a larger constant holds on $\mathcal D$.
Choose $\delta\in\{-1,1\}$ to be the sign of $q(s_*)$.
On $g\ge S^{1/100}$ the sign equals $\delta$ by continuity and~\eqref{ic:shape}.
Elsewhere in $\mathcal D$ both $g$ and $r$ are $O(S^{1/100})$.
Consequently, on $\mathcal D$,
\begin{align}
 Y/h&=\delta g+O(S^{1/100}),\notag\\
 U&=U_*+(\gamma_*h/\alpha)\tau_0+O(h S^{1/20}),\label{ic:local}\\
 \left\|\dot X-(A/B_0)z'+2\alpha g^2\right\|_{L^2(\mathcal D,\,\dd \tau_0)}
 &\le C S^{1/100}.\notag
\end{align}
For the second line use $K_z=\gamma$, $\operatorname{Lip}(\gamma)\le C S^{-1/100}$, and integrate $z'-\gamma$ using~\eqref{ic:variance}.
For the third, substitute $K$ for $v$, $e$ for $T$ and $a/\gamma$ for $A/B_0$.
The integrated errors are bounded by $C\sqrt{G/h}+C\epsilon\sqrt{|\log h|}$ in $L^2(\dd \tau_0)$.
The remaining expression is $-2ar^2$, which gives the estimate by~\eqref{ic:shape}.
Using~\eqref{ic:local} in $M_2$ gives the contribution
\begin{equation}\label{ic:core}
 -2\delta h^2 U_*\int_{\R}g^3\,\dd \tau_0
 +O\big(h^2(|U_*|+h)S^{1/200}\big).
\end{equation}
The term involving $\tau_0 g^3$ integrates to zero by symmetry.
The powers of $|\log h|$ from Cauchy--Schwarz and from $U$ are absorbed by the loss in the exponent.
Taking $C_2$ sufficiently large makes the extension of the integral of $g^3$ to $\R$ negligible by exponential decay.

By~\eqref{ic:shape} and $\int_\R g^2=1/\alpha$, the integral of $r^2$ off $\mathcal D$ is at most $C h S^{1/100}$.
On $J$ one has
\begin{equation}\label{ic:long}
 |\dot X-(A/B_0)z'|\le C(r^2+d+\epsilon),
\end{equation}
by substitution of $K$ as in~\eqref{ic:local}.
By~\eqref{ic:anchor},~\eqref{ic:rough} and $\|(t'-b,\,z'-\gamma)\|_2\le C\sqrt E$,
one has $|U(0)|=o(S)$.
By~\eqref{ic:long}, \(W^2|Y|\le Mr\), \(|U|\le CS\) on \(J\) and Cauchy--Schwarz, the part of \(M_2\) off \(\mathcal D\) is bounded by
\begin{equation}\label{ic:far}
 CSh\left(\int_{I\setminus\mathcal D} r^2+G+ S\epsilon^2\right).
\end{equation}
Thus~\eqref{ic:pen},~\eqref{ic:first} and~\eqref{ic:core} give $|U_*|=o(S)$, since $\int g^3$ is bounded below.
Since $\gamma\ge1/32$ and $\int_I|z'-\gamma|\le L=o(S)$, we deduce $|s_*|=o(S)$.
In particular $W=1$ and $W'=0$ on $\mathcal D$.

\medskip\noindent\textit{Part~\ref{ic:i}. Improving the bound on the tails.}
By~\eqref{ic:shape} there is a fixed $C_3>0$ such that $r\le1/2$ when $|s-s_*|\ge C_3h$.
In this region $H(r)\ge r$.
Insert~\eqref{ic:cutpoint} in~\eqref{ic:ode} and absorb the term $C\sqrt h\,r/S$ and the term $C S^{-1/100}Mr$.
Multiplication by $2r$ and Young's inequality yield
\begin{equation}\label{ic:decay}
 M\partial_{\rm out}(r^2)+c r^2
 \le C\big(d^2+(\epsilon^2+h^3/S^2){\bf1}_J\big)
\end{equation}
for an absolute $c>0$.
Solving~\eqref{ic:decay} on each side and integrating off $\mathcal D$ gives
\begin{equation}\label{ic:tailsharp}
 \int_{I\setminus\mathcal D} r^2\le C\big(G+ S\epsilon^2+h^3/S\big).
\end{equation}
In fact the kernel $(1/M)\exp(-c\tau/M)$ for $\tau>0$ has integral $1/c$.
The contribution from the initial value is at most $Ch^4$ by increasing $C_2$ if necessary.
The estimates~\eqref{ic:core} and~\eqref{ic:far} remain valid for this fixed choice.

We next record a bound without the factor $|\log h|$.
On $\mathcal D$ the integral of $r$ is at most $Ch$ by~\eqref{ic:shape} and integrability of $g$.
Cauchy--Schwarz on $J\setminus\mathcal D$ and~\eqref{ic:tailsharp} give
\begin{align}
 \int_I r&\le C(h+\sqrt{SG}+S\epsilon),\notag\\
 L&\le C(h+\sqrt{RG}+S\epsilon),\label{ic:lone}\\
 \epsilon&\le C(h/R+\sqrt{G/R}).\notag
\end{align}
The second line follows from $|K-p|\le2a r$ and~\eqref{ic:variance}.
For the third, combine the second with~\eqref{ic:fit} and $P\le Ch$, absorbing $C S\epsilon/R$.

Since $W'=0$ on $\mathcal D$, equations~\eqref{ic:cutpoint} and~\eqref{ic:tailsharp} imply
\begin{align*}
 \int_J r|W'|\,|Y|
 &\le C\sqrt h\,S^{-1}\int_{I\setminus\mathcal D} r^2
       + C h^{3/2} S^{-1/2}\left(\int_{I\setminus\mathcal D} r^2\right)^{1/2}\\
 &\le \eta G+C_\eta h^2 S^{-1/2}
\end{align*}
for every fixed $\eta>0$ and sufficiently small $S$.
Here $S\epsilon^2\le C(S h^2/R^2+ SG/R)$ by~\eqref{ic:lone}.
The remaining terms of~\eqref{ic:error} satisfy the same last bound by~\eqref{ic:lone} and $h\sqrt{G/R}\le\eta G+h^2/(4\eta R)$.
Also $S^{-1/100} L^2\le C S^{-1/100}(h^2+RG)$.
Insert these bounds into~\eqref{ic:budget} and~\eqref{ic:balance}.
Taking $\eta$ small and using the same quadratic identity as in~\eqref{ic:first} proves
\begin{equation}\label{ic:sharp}
 G+P+(M-h)^2/h\le C h^2 S^{-1/2}.
\end{equation}
Estimate~\eqref{ic:sharp} proves part~\ref{ic:i}.

\medskip\noindent\textit{Part~\ref{ic:ii}.}
By~\eqref{ic:tailsharp},~\eqref{ic:lone} and~\eqref{ic:sharp}, the contribution~\eqref{ic:far} is now at most $C h^3 S^{1/2}$.
Use $|M_2|\le h^2P$ and~\eqref{ic:core} to obtain $|U_*|\le C h S^{1/200}$ by absorption.
Since $(K_t,K_z)=(b,\gamma)$, the last bound of~\eqref{ic:lone} and~\eqref{ic:anchor} imply $|U(0)|\le C h S^{1/4}$ by~\eqref{ic:sharp}.
Integration from $0$ to $s_*$ gives
\[
 |s_*|/32\le |U_*|+|U(0)|+C\sqrt{|s_*|G}.
\]
Young's inequality and~\eqref{ic:sharp} imply part~\ref{ic:ii}.

\medskip\noindent\textit{Part~\ref{ic:iii}.}
For $|s|\le\ell$ part~\ref{ic:ii} gives $|\tau_0|\le C S^{1/5000}$.
Consequently $1-r\le C S^{2/5000}$ by~\eqref{ic:shape} and the Taylor estimate for $\sech$ at zero.
Formula~\eqref{ic:K} and the Lipschitz bound on $p$ give
$|K-(b(0),\,\gamma(0),\,-a(0)e(0))|\le C S^{1/5000}$.
Finally, $\int_I|v-K|^2\le C G$ by~\eqref{ic:variance} and $G/\ell\le C S^{1/5000}$ by~\eqref{ic:sharp}.
The triangle inequality now gives part~\ref{ic:iii}.

\medskip\noindent\textit{Part~\ref{ic:iv}.}
The assertions follow from~\eqref{ic:variance},~\eqref{ic:sharp},~\eqref{ic:local} and the bound on $U_*$ in part~\ref{ic:ii}.
\end{proof}
\creditB{Adapted the comparison vector and the estimate for the length of a plateau from the cited manuscript.
Introduced the longitudinal difference, proved the estimate on the tails using the old comparison hypothesis, and estimated the translation with two cubic moments.}

\subsection{Variation of the observations}\label{iv:variations}
\revision{modified}{Specified the endpoint at zero in the first chord estimate.}
We first describe uniform estimates used at the previously constructed scales.
When a replacement on an interval leaves its two endpoints fixed, write $\Delta F$ for the change of the full primitive increment there.
For an interval to the right of the crossing keep $\zeta$ fixed.
For one to the left change $\zeta$ by $-\Delta F$.
Thus the primitive on the side towards the crossing stays fixed.
For disjoint replacements these rules add.
The same conventions apply to derivatives of variations.
Together with~\eqref{iv:diff} they express each change of a primitive observation as the integral of the difference on the changed interval, with weight $m_\pm$ on the right and $m_\pm-1$ on the left.

The following estimates pertain to a scale already treated by Lemma~\ref{ic:main}.
The forms $l_{n,b}\Psi$ will be polynomial approximations on the region $|t|\le 2S$ of
\begin{equation}\label{iv:forms}
 \omega_1=A Y^2 T_1\cdot\dd x,\qquad
 \omega_2=U Y\big(T_1\cdot\dd x-(A/B_0)\dd z\big).
\end{equation}
Here $T_1$ is the planar vector called $T$ in that lemma, and $U=z-z_c$.
Subsection~\ref{iv:fit} below supplies the approximation to order $O(h^6)$ in $C^1$, on a neighbourhood of radius $cS$ of the part considered.
It also gives $|U|+|Y|\le CS$, bounded first derivatives of $Y$, and bounds $C S^{-1/100}$ for the first derivatives of $A,B_0,T_1$.
Consequently the first derivatives of the two polynomial forms are $O(S)$ there and the coefficients are $O(S^2)$.
On the core $|s|\le 3h S^{1/5000}$ they are respectively $O(h)$ and $O(h^2)$, because $W=1$, $|Y|\le Ch$ by Lemma~\ref{ic:main}, and~\eqref{ic:anchor} with~\eqref{ic:sharp} gives $|U(0)|\le ChS^{1/4}$.
These local bounds hold on chord homotopies of length at most $h S^{1/5000}$ in the core, and of length at most $h^2 S^{-3/4}$ in the full region, by the derivative bounds.
Here and below the core bounds on the derivatives concern the polynomial forms.

For $n$ fixed put
\begin{equation}\label{iv:radii}
 \ell_n\coloneq h_n S_n^{1/5000},\qquad m_n'\coloneq h_n^2 S_n^{-3/4}.
\end{equation}
We will have the progress estimate
\begin{equation}\label{iv:progress}
 \sgn(s)t(s)\ge .90 |s|\qquad (|s|\ge\ell_n).
\end{equation}
For intervals in either half of the parameter domain and their chords, a right replacement can therefore affect a primitive observation on that side only where $0\le t\le 2S$, or where $|s|\le\ell_n$ allows $t<0$.
On the left the analogous assertion holds with the signs exchanged.
For a chord of length at most $m_n'$ all the intervening points that contribute are in the stated neighbourhood, since $|t|\le 2S+O(m_n')$ implies $|s|\le 3S$ by~\eqref{iv:progress}.
For a chord of length at most $\ell_n$ with zero as an endpoint the weights are constant there.
The weight derivatives contribute at most $C S^2/S=CS$ on the full region.
The anchor forms $f_{n,l}(t)q_{0,i}\,\dd t$ and $k_n(t)z\,\dd t$ have exterior derivatives bounded by $C/R$ and $C/S$, respectively, and vanish on the core.

For an interval $I'$ of length $r$ write $V^2=\int_{I'}|v-\bar v|^2$ with $\bar v$ the mean velocity.
The linear homotopy to the chord has displacement at most $\sqrt r\, V$ and velocities bounded by $1.02$.
For any $C^1$ form the change of the line integral is bounded by the supremum norm of its exterior derivative there times $C r^{3/2}V$.
To obtain the estimate, differentiate along the homotopy and integrate by parts, using the fixed endpoints.
The same estimate applies to the change of $\zeta$ with a bounded coefficient, as $\Psi$ is fixed.
Summing the estimates through $n$, using lacunarity and boundedness of $\zeta$, gives changes of the nonlength terms bounded by
\begin{equation}\label{iv:chordcost}
 C r^{3/2}V\,H_n,\qquad
 H_n=
 \begin{cases}
 h_n^{-1} & \text{with one endpoint at zero, } r\le\ell_n,\\
 S_n h_n^{-2}& \text{on either side, } r\le m_n'.
 \end{cases}
\end{equation}
The endpoint reward does not change.
The first bound in~\eqref{iv:chordcost} applies at preceding indices since their cores contain the new core.
The second applies since \(m_n'\le m_i'\) for \(i\in\{j,\ldots,n\}\).
The constant includes $A_0$.
\creditB{Separated the radius for intervals touching zero from the smaller radius used to prove positive clock speed away from zero.
Derived the corresponding bounds for the two first variations.}

\subsection{An inverse for the finite list of equations}\label{iv:inverse}
\revision{modified}{Retained the finite variations and the triangular inverse, and harmonized differential notation.}
Assume the conclusions of Lemma~\ref{ic:main}, the local form estimates of Subsection~\ref{iv:variations}, and~\eqref{iv:progress} through a given index $n$.
Assume also the derivative formula $\dd_x Y=A F_1$, where $F_1$ is the rotation of $T_1$ by $\pi/2$, with $T_1$ a unit vector.
The derivative formula follows from the use of signed distance in Subsection~\ref{iv:fit}.
At each scale choose position variations of the three free nonclock coordinates with the convention for $\zeta$ in Subsection~\ref{iv:variations}.
We claim that the Jacobian of the signed components in~\eqref{iv:data} through $n$ has a right inverse in these variations with bounded norm for the sum norm.
The changes of length and $|\zeta|^2$ in each unit column have bounded first derivatives.
The bounds can be fixed independently of $A_0$ once $X_j$ is sufficiently large for this fixed $A_0$.

At the current index take two variations in the planar direction $e(0)$ on each side of zero with scalar profiles $\psi(a(0)s/h)$ supported in $(1,3)$ or $(-3,-1)$.
On the support one has $|t|<S$, so a primitive reading on the same side changes by the corresponding increment, up to a common minus sign on the left.
There is no change on the other side.
Write $\alpha=a(0)$, $\gamma_*=\gamma(0)$ and $r=\alpha s/h$.
Since $|s_*|=o(h)$, by Lemma~\ref{ic:main}\ref{ic:iv} the limiting tests of $\psi'$ are
\begin{equation}\label{iv:test}
 \alpha\sech^2(2\alpha r),\qquad
 \delta(\gamma_*/\alpha)r\sech(2\alpha r).
\end{equation}
For the terms with a differentiated variation, the limits in~\eqref{iv:test} follow by changing variables in~\eqref{iv:forms}.
Those with a differentiated coefficient are $o(1)$ after normalization.
In fact $\dd_x Y[e(0)]=o(1)$ by~\eqref{ic:fit}, $|Y|+|U|=O(h)$ there, and derivatives falling on the remaining coefficients cost at most $C S^{-1/100}$ multiplying $O(h^2)$ over a length $O(h)$.
The polynomial approximation gives an error $O(h^4)$.
The two functions in~\eqref{iv:test} are independent modulo constants on either interval by analyticity, decay at infinity, and parity.
Hence two smooth compactly supported profiles yield an invertible matrix.
By compactness of the possible $\alpha,\gamma_*,\delta$ a fixed finite list suffices, with uniformly bounded inverses.

For each outer average take a bump in the corresponding coordinate equal to one on the support of its density and zero on the other supports, evaluated at $t/R$ in rescaled variables.
For the middle average take a $z$ bump supported in $3<t/S<4$ equal to one on its support.
These variations have no effect on the primitive averages at this scale since their weights are zero there.
They give the identity on the remaining rows by signed integration in $t$.
The inner variations do not meet the anchor supports.
All the bumps have bounded suprema and bounded integrated absolute derivatives, by~\eqref{iv:progress} for the clock bumps.
Consequently the first derivatives of length and \(|\zeta|^2\) are bounded.

A variation at $i$ does not change any later reading, even at finite small amplitudes.
For the primitive readings we use the fixed value towards the crossing and~\eqref{iv:progress}, since the smallest distance of its support from zero is at least $c h_i$.
For any $l\in\{j,\ldots,i-1\}$, the change in a unit column is bounded in sum norm by $C R_i/h_l$.
Indeed the support has length $O(R_i)$ inside the earlier core, and the exterior derivatives there have the normalized bound $C/h_l$ as in~\eqref{iv:chordcost}.
The sum over $l<i$ tends uniformly to zero with $S_j$.
The block diagonal inverse and a geometric series thus give the asserted inverse.
For any finite system the second derivatives in the chosen parameters of the nonlength observations and of $|\zeta|^2$ are bounded by a fixed power of $S_n^{-1}$ on a sufficiently small ball of radius a fixed power of $S_n$.
The second derivative estimate follows by differentiating the fixed polynomial forms with the clock unchanged and using the bounds $C/h_n$ on the velocity variations.
For the length the same estimate holds on this ball since the speed stays away from zero.
The number of indices is bounded by $S_n^{-1}$.
Fix $A_0$ greater than twice the product of the inverse bound and the unit column bound for the cost, and at least $100$.
All assertions using convergence at small scales can now be imposed by increasing $X_j$.
\creditB{Derived the two independent tests for the modified moments and the bounded inverse, including the effect of the initial primitive and all later observations.}

\subsection{The older constraints on a short interval}\label{iv:older}
\revision{modified}{Used the new exponent in the bounds for older constraints and harmonized the notation for the differential.}
Let $n>j$ and suppose the preceding conclusions on variations hold through $n-1$ on the pair under consideration.
Assume
\[
 \eta\coloneq\LL_{n-1}(c,\zeta)-\mu_{n-1}\le 5h,\qquad
 \mu_{n-1}\le2.2T .
\]
Suppose that on $I=[-R,R]$ the mean velocity differs from $e_n$ by at most $.002$ and that~\eqref{iv:progress} holds for $|s|\ge R$.
We construct a smooth comparison path $c_0$ on $I$ with the same endpoints, constant speed $b_c$ and unit direction $p$ satisfying the bounds of Lemma~\ref{ic:main}.
Its first coordinate is affine.
Its derivatives and those of $p$ through order $m+4$ are bounded by fixed powers of $S_{n-1}^{-1}$.
For $E,L$ of that lemma we prove
\begin{align}
 E&\le \eta+C S^{-1/100}L^2,\qquad E\le 2\eta,\label{iv:lower}\\
 R |1-b_c|&\le C L .
 \label{iv:speed}
\end{align}
If $\eta=0$, $c=c_0$ on $I$.
For the upper comparison assume in addition that $\eta=0$.
For any central replacement $v$ with the same ends, $\int_I|v'|\le 5R$ and $\int_I |v'-p|\le C h$, exterior variations and a change of $\zeta$ give a corrected pair with
\begin{equation}\label{iv:upper}
 \LL_{n-1}(\text{corrected pair})\le
 \mu_{n-1}+\int_I\big(N(v')-p\cdot v'\big)\,\dd s+C S^{-1/100}h^2 .
\end{equation}

For the proof, first make a central replacement, leaving $\zeta$ fixed.
On the old supports the new clock cannot occur inside $I$ since $|t|\le7R$ there and $R\ll S_{n-1}$.
The changes of all signed errors are therefore $J_0(v)-J_0(c)$, where the only nonzero rows are the positive primitive readings
\[
 h_i^{-2}\int_I l_{i,b}\Psi,\qquad i\in\{j,\ldots,n-1\},\quad b\in\{1,2\}.
\]
Denote the exterior inverse from Subsection~\ref{iv:inverse} by $M_0^{-1}$ and the row of cost derivatives of length plus $|\zeta|^2$ by $\lambda_0$.
Take exterior parameters $-M_0^{-1}(J_0(v)-J_0(c))$.
The supports are outside $I$.
The sum norm of these parameters is at most
\[
 C S_{n-1}^{-C_\Lambda} R \int_I |v'-c'|
\]
for a fixed exponent $C_\Lambda$, by the fixed-end homotopy estimate.
In particular they are in the ball of the second derivative estimates above if $P$ is large.
The changes of the signed errors on disjoint intervals add exactly, including the linear effect of the change of initial primitive.
Their first-order terms cancel.
By Taylor's formula and the triangle inequality for the penalties, the actual change $\Delta$ of the older cost satisfies
\begin{equation}\label{iv:delta}
 -\eta\le\Delta\le\int_I\big(N(v')-N(c')\big)
 -\mathcal J(v)+\mathcal J(c)
 +C S_{n-1}^{-C_\Lambda'}\left(\int_I |v'-c'|\right)^2 ,
\end{equation}
where $\mathcal J=\lambda_0 M_0^{-1}J_0$ is the integral of a polynomial one-form $\omega$ depending only on $(z,x)$, with no clock component.
The corrected pairs are admissible since their length change is $o(T)$.
The exponent $C_\Lambda'$ and other fixed powers below may be increased finitely many times.

Put $\mathcal B_{ab}=\partial_a\omega_b-\partial_b\omega_a$.
On a fixed ball the field and its derivatives through order $m+5$ have bounds by fixed powers of $S_{n-1}^{-1}$.
We use a curve solving
\begin{equation}\label{iv:mag}
 c_0''=-|c_0'|\mathcal B(c_0)c_0'
\end{equation}
with the prescribed endpoints.
For completeness, on the ball of velocities within $.01$ of the chord velocity, fix the initial point and integrate the given velocity to get a trial position.
Evaluate the right side on this trial and solve the linear second derivative equation with these endpoints.
The difference of the resulting velocity from the chord velocity is bounded by $4R$ times the supremum of the forcing, by integration and the prescribed mean.
The Lipschitz constant in the velocity sup norm is at most $C R S_{n-1}^{-C_\Lambda'}$, using the bound $2R$ times that norm for position differences.
Thus the map on velocities is a contraction into the ball for large $P$.
The fixed point has constant speed by skew symmetry.
Its direction differs from the chord velocity by at most its normalization error and $O(R S^{-1/100})$.
It satisfies $b\ge .97$ and $1/32\le a,\gamma\le1/8$ in the notation of Lemma~\ref{ic:main}.
Since the clock row is zero, $b$ is constant.
The derivative estimates follow by repeated differentiation of~\eqref{iv:mag}.

For variations vanishing at the ends, integration by parts gives
$\dd\mathcal J(c_0)[u]=\int_I u\cdot\mathcal B(c_0)c_0'=\int_I p\cdot u'$.
For a curve $v$ with those ends the error of this linearization is at most
$C S_{n-1}^{-C_\Lambda'}(\int_I|v'-c_0'|)^2$.
Expand the coefficients against $c_0'$ to first order and against $v'-c_0'$ to zeroth order, using $\|v-c_0\|_\infty\le\int_I|v'-c_0'|$.
The common clock endpoints give~\eqref{iv:speed} by integration since $b\ge.97$.
Hence $\int_I |c'-c_0'|\le C L$.
Taking $v=c_0$ in~\eqref{iv:delta} gives the first estimate of~\eqref{iv:lower}.
The second follows by absorbing $C S^{-1/100} L^2\le C R S^{-1/100}E$ using the support inequality.
When $\eta=0$ we therefore have $c'=p$, $b_c=1$ and $c=c_0$.
For this exact older minimizer the bound $\int_I|v'-p|\le Ch$ is also a bound on $\int_I|v'-c'|$.
Using~\eqref{iv:delta} and the linearization of $\mathcal J$ at $c=c_0$, and recalling that $N(c')=p\cdot c'=1$, gives~\eqref{iv:upper}.

For $n=j$ the comparison direction is $p=e_j$ and the comparison path is the line of the unpenalized minimizer.
The global support inequality gives $E\le\eta$ on $I$, and the upper comparison for that line holds without exterior corrections.
Only these two estimates and the constant direction are needed at the first index.
\creditB{Used the magnetic equation with its fixed-end contraction argument and estimated the remainder by the squared integrated velocity difference.
The affine clock is a consequence of the new forms having only nonclock components.}

\subsection{Fitting the data and constructing the trial}\label{iv:fit}
\revision{modified}{Adapted the approximation and rounding estimates to the new scale notation.}
Fix a minimizer of the preceding problem, satisfying the assumptions of Subsection~\ref{iv:older}, or use the line at the first scale.
Denote this selected central portion by $\bar c=(\bar t,\bar z,\bar x)$, with direction $\bar p=(\bar b,\bar\gamma,\bar a\bar e)$, in $N$-arclength.
It has $\bar t(s)=\bar b s$ by Subsection~\ref{iv:older}.
Let $z_c=\bar z(0)$.
In a neighbourhood of $z_c$ use
\[
 A(z)=\bar a(\bar z^{-1}(z)),\quad
 B_0(z)=\bar\gamma(\bar z^{-1}(z)).
\]
Use planar arclength $\lambda(s)=\int_0^s\bar a$ and let $\Gamma$ be the oriented planar arc $\Gamma(\lambda(s))=\bar x(s)$.
Let $\mathbf n$ be its counterclockwise unit normal.
In the coordinates $x=\Gamma(l)+d\,\mathbf n(l)$ use the signed distance $D_0(x)=d$ and the unit tangent $T_1(x)=\Gamma'(l)$.
Thus $\nabla D_0$ equals the counterclockwise rotation $F_1$ of $T_1$.
Take $Y=A(z)D_0(x)$ and $U=z-z_c$ in~\eqref{iv:forms}.

For any fixed $C_*>0$ these functions are defined on the ball of radius $C_*S$ at $(z_c,\bar x(0))$ for large $X_j$.
In fact $\bar z'\ge1/32$, and the planar normal coordinate map has orthogonal derivative at $(0,0)$.
On a square of side comparable to $R$ about that point the derivative differs from this orthogonal matrix by $O(R S^{-1/100})$, by the bounds from Subsection~\ref{iv:older}.
Subtracting the affine part and applying the contraction principle gives an inverse on a ball of radius comparable to $R$.
Repeated implicit differentiation bounds all derivatives through order $m+1$ by fixed powers of $S_{n-1}^{-1}$, or by constants at $j$.
We take $P$ large enough that all fixed products used below are at most $C S^{-1/100}$.
In particular the first derivative of $Y$ is bounded since $|D_0|\le C S$ on the smaller ball.

Replace each coefficient of~\eqref{iv:forms} by its Taylor polynomial of degree $m$ at $(z_c,\bar x(0))$.
Expand in $\Psi$ and round the coefficients to the nearest multiples of $S^{100\Lambda}$ to obtain $l_{n,1},l_{n,2}$.
The coefficient sizes before rounding are at most $C S^{-1/100}$ by the derivative bounds, and the $C^1$ error on the smaller ball is $O(S^m S^{-1/100}+S^{100\Lambda})=O(h^6)$.
Take as $d_{n,l}$ and $d_n$ the rounded values of the corresponding averages of the selected older minimizer.
Only the central portion contributes by~\eqref{iv:progress} outside $I$ and the affine clock.
The radius constant $C_*$ can be fixed larger than $100$, as will also suffice in Subsection~\ref{iv:matching}.

We now make a trial insertion keeping $\bar t$ and $\bar z$ fixed.
Put $\alpha=\bar a(0)$, $H=h/\alpha$, $u=s/H$ and $g(u)=\sech(2\alpha u)$.
Choose a fixed smooth cutoff $\chi$ equal to one on $[-1,1]$ and zero off $[-2,2]$.
Put $L_0=C_5h|\log h|$ with fixed $C_5$ large enough that $g\le h^{10}$ when $|s|\ge L_0$.
Replace the planar position by
\begin{align}
 l(s)&=\lambda(s)-H\chi(32s/R)\tanh(2\alpha u),\notag\\
 d(s)&=H\chi(s/L_0)g(u),\qquad
 x_{\rm tr}(s)=\Gamma(l(s))+d(s)\mathbf n(l(s)).
 \label{iv:trial}
\end{align}
Use the old arc unchanged for $|s|\ge R/16$.
The formula only uses parameters in the arc, since $H=o(R)$.
On $|s|\le2L_0$ its planar velocity is
\begin{equation}\label{iv:trialvel}
 \alpha(1-2g^2)\bar e(0)-2\alpha g\tanh(2\alpha u)\mathbf n(0)
 +O(h S^{-1/50}).
\end{equation}
Indeed $\lambda'=\bar a(s)=\alpha+O(S^{-1/100}L_0)$,
$\Gamma'(l)=\bar e(0)+O(S^{-1/100}L_0)$ and the terms with differentiated normal are $O(h S^{-1/100})$.
The derivative of the cutoff in $d$ contributes $O(h^{10})$ since it acts on the tail.
We use $|\log h|^k=O(S^{-1/100})$ for each fixed $k$.
Together with the unchanged components, the leading velocity frozen at zero has unit norm and clock component greater than $.97$.
The integral of its excess over the supporting plane with normal $\bar p(0)$ is
$\int_{\R}2\alpha^2 g^2\,\dd s=2h$.
The discarded tails and the errors in~\eqref{iv:trialvel} and in the supporting direction cost $O(h^2 S^{-1/20})$ on the central interval.
On the remaining part of the replacement the velocity difference from $\bar p(s)$ is $O(h/R+h S^{-1/100})$ by~\eqref{iv:trial}.
The squared difference integrates to $O(h^2/R)$.
The excess has this same bound by the quadratic contact of $N$ with the support plane near $\bar p$.
The integrated absolute velocity difference on the whole replacement is $O(h)$, by exponential decay of $g$ on the central part and the preceding bound elsewhere.
By~\eqref{iv:upper}, including its exterior corrections, the old cost of the trial is therefore at most $\mu_{n-1}+2h+C h^2 S^{-1/2}$.

Take the four primitive targets $a_{n,b,\pm}$ to be the rounded readings on this corrected trial, before division by $h^2$.
The initial vector stays bounded and all monomial primitives are uniformly bounded, so the sizes meet the restriction following~\eqref{iv:weight}.
The anchor values are unchanged before rounding, since the positive outer intervals occur after the return to the old arc and $z$ is unchanged throughout the central interval.
All the new penalties on this trial together are $O(h^{-2}S^{100\Lambda})$.
We have proved
\begin{equation}\label{iv:increment}
 0\le\mu_n-\mu_{n-1}\le 2h+C h^2 S^{-1/2}.
\end{equation}
Also, by~\eqref{iv:diff},
\begin{equation}\label{iv:targets}
 a_{n,1,+}-a_{n,1,-}=-h^3/3+O(h^4 S^{-1/4}),\qquad
 a_{n,2,+}-a_{n,2,-}=O(h^4 S^{-1/4}).
\end{equation}
To check the latter estimates, use the exact forms~\eqref{iv:forms} at a cost $O(h^6)$.
Outside $|s|\le2L_0$ on the support of the weight one has $Y=0$.
Inside that interval $w_n=1$ and
\[
 Y/h=g+O(h S^{-1/50}),\quad
 U/H=\bar\gamma(0)u+O(h S^{-1/50}),\quad
 \dot X=\alpha(1-2g^2)+O(h S^{-1/50}).
\]
Also $B_0=\bar\gamma(s)=\bar z'(s)$ and $A=\bar a(s)$.
Changing variable to $u$, the two leading integrals are
$\alpha h^3\int_\R g^2(1-2g^2)=-h^3/3$ and a constant multiple of $h^3\int_\R u g^3=0$.
The normalized errors integrate to $O(h S^{-1/50}(1+|\log h|)^2)$, giving~\eqref{iv:targets}.
\creditB{Constructed the polynomial rows by Taylor expansion in normal coordinates, inserted the kink with tangential return on the larger interval, and bounded the changes of cost and targets.}

\subsection{Comparing a near minimizer with the selected arc}\label{iv:matching}
\revision{modified}{Adapted the comparison with a near minimizer to the new scale notation.}
Suppose the data at $n$ have been chosen as in Subsection~\ref{iv:fit} and
\begin{equation}\label{iv:near}
 \LL_n(c,\zeta)\le\mu_n+h^3 .
\end{equation}
By~\eqref{iv:increment}, its old excess is at most $5h$.
Assume the hypotheses of Subsection~\ref{iv:older} on this pair.
Use its direction $p=(b,\gamma,ae)$ there, or $e_j$ at the first index.
Write $Y_0=(z,x)$, $V_0=(\gamma,ae)$, and let $\bar Y_0=(\bar z,\bar x)$ be from the selected old minimizer, with clock $\bar b s$.
Let $P_0$ be the sum of the absolute errors in all the anchor rows of~\eqref{iv:data}, excluding the primitive readings.
We have, by~\eqref{iv:lower} and the support inequality,
\begin{equation}\label{iv:start}
 E\le C h,\quad L\le C\sqrt{Rh},\quad P_0\le C h,
 \qquad |t(s)-bs|\le L\quad(s\in I).
\end{equation}

We first compare the smooth functions
\[
 Q(t)\coloneq Y_0(0)+\int_0^{t/b}V_0(s)\,\dd s,\qquad
 \bar Q(t)\coloneq\bar Y_0(t/\bar b)
\]
on $[-R/2,R/2]$.
We claim that
\begin{equation}\label{ic:interp}
 \|Q-\bar Q\|_\infty+R\|Q'-\bar Q'\|_\infty
 \le C(L+P_0+h^3).
\end{equation}
Indeed $|Y_0(s)-Q(t(s))|\le C L$ when $|t(s)|\le R/2$ by~\eqref{iv:start}, and all such visits are in $I$ by the assumed exterior progress.
Replacing $Y_0$ by $Q$ in the outer observations costs $O(L)$ since the densities are bounded by $C/R$ and $|I|=2R$.
Integration of functions of the clock alone is exact by the chain rule, even at reversals.
Thus the $m+1$ averages of $Q-\bar Q$ are bounded by $C(L+P_0+S^{100\Lambda})$.
After scaling $t=R v$, the Taylor polynomial at zero of degree $m$ approximates the difference in $C^1$ on $[-1/2,1/2]$ to within $C R^{m+1}S^{-1/100}\le C h^3$.
The $m+1$ rescaled averages determine any polynomial of degree at most $m$.
A real polynomial in their kernel has a zero in each of the disjoint intervals spanned by their supports.
Boundedness of the inverse in finite dimension proves~\eqref{ic:interp} componentwise.

Define $\epsilon=C_6((L+P_0)/R+h^2)$ for a sufficiently large constant $C_6$.
By~\eqref{ic:interp}, the unit directions obtained by normalizing $(1,Q')$ and $(1,\bar Q')$ differ by at most $C\epsilon$ for the same clock value.
The difference between evaluation at $bs$ and at $t(s)$ costs at most $C S^{-1/100}L$.
For $|s|\le 6S$ the distance of $Y_0(s)$ to $\bar Q(t(s))$ is at most $C(L+P_0+h^3)=o(S)$.
Consequently all these positions lie in the ball used for~\eqref{iv:forms}.
The Lipschitz bounds on $T_1,A,B_0$ give $|T_1-e|+|A-a|+|B_0-\gamma|\le\epsilon$ after fixing $C_6$.
Differentiating $Y=A(z)D_0(x)$ yields~\eqref{ic:fit}, since $\nabla D_0$ is the rotated tangent.
For the definition on all of $I$, multiply this expression by a smooth spatial cutoff equal to one on the smaller ball containing the visits with $|s|\le 6S$, supported in the normal coordinate neighbourhood, and extend by zero.
By~\eqref{iv:start}, the cutoff does not change $Y$ on any visit to $J$.

To see~\eqref{ic:anchor}, compare $z(s)$ with the first component $\bar Q_z(t(s))$ on $|s|\le6S$.
The absolute difference between their derivatives is at most
\[
 |z'-\gamma|+C|t'-b|+C\epsilon
\]
by the same direction estimate.
The middle anchor has total signed mass one and bounded absolute mass, and is supported on this parameter interval by~\eqref{iv:start}.
Integrating the derivative bound from zero, using Cauchy--Schwarz, and comparing its average with the rounded target gives
\[
 |z(0)-z_c|\le C(P_0+S^{100\Lambda}+S\epsilon+
 \sqrt S\,\|(t'-b,\,z'-\gamma)\|_{L^2(I)}) .
\]
The bound gives~\eqref{ic:anchor}.

Use the exact moments~\eqref{ic:meas} and let $P$ in Lemma~\ref{ic:main} denote its penalty~\eqref{ic:pen}, independently of the integer in the scale sequence.
By~\eqref{iv:diff},~\eqref{iv:targets} and the uniform polynomial approximation on all visits,
$P\le E_n(c,\zeta)+C h^2 S^{-1/4}$.
Combining~\eqref{iv:lower},~\eqref{iv:increment} and~\eqref{iv:near} gives~\eqref{ic:budget}.
Lemma~\ref{ic:main} now applies.
All the neighbourhood and derivative bounds used in Subsection~\ref{iv:variations} follow from the ball and derivative estimates here and in Subsection~\ref{iv:fit}.
\creditB{Used the signed outer averages to interpolate the direction and a separate longitudinal average to determine the value at the crossing to the required accuracy.
Verified the hypotheses of the single insertion lemma without imposing a fixed midpoint on competitors.}

\subsection{Propagation of the velocity averages}\label{iv:propagate}
\revision{modified}{Connected propagation of the two velocity averages with the interior example in the combined proof.}
For a pair satisfying the previous conclusions through $n$, suppose $\LL_n\le\mu_n+\eta$ with $\eta\ge0$.
Use either interval and corresponding bound of~\eqref{iv:chordcost}.
By strong convexity of $N^2/2$, replacing the interval of length $r$ by its chord saves at least $cV^2$ in length.
Indeed the integral of $N(v)^2/2-N(\bar v)^2/2$ is at least $cV^2$, and $(1-N(\bar v)^2)/2\le1-N(\bar v)$.
The replacement remains admissible.
Comparing the saving with~\eqref{iv:chordcost} gives
\begin{equation}\label{iv:prop}
 V^2\le C(r^3 H_n^2+\eta),\qquad
 |\bar v_r-\bar v_d|\le C(d H_n+\sqrt{\eta/r})
 \quad (0<r\le d)
\end{equation}
for intervals nested at a common endpoint for which all intermediate lengths qualify.
For the second bound use Cauchy--Schwarz on the larger interval for two comparable lengths and sum over successive halvings up to a last comparable pair.
At an infinite minimizer the same bounds with $\eta=0$ hold for intervals and chords on one side of zero staying in $|t|>R_{n+1}/3$ with the corresponding sign.
All later observations stay unchanged by the adjustment of the primitive in Subsection~\ref{iv:variations}.
\creditB{Proved the two velocity propagation bounds on their separate domains and specified when later observations are unchanged at the infinite minimum.}

\subsection{Induction and the infinite problem}\label{iv:induction}
\revision{modified}{Specified the common sign of the two one-sided means at each scale and its dependence on parity.}
\revision{modified}{Explained why later observations remain unchanged and the variations stay admissible.}
\begin{proof}[Proof of Proposition~\ref{iv:main}]
We use Lemma~\ref{ic:main} at each scale, Subsection~\ref{iv:inverse} to restore all previous conditions in the cost comparison, and~\eqref{iv:prop} to pass to the next central interval.

\medskip\noindent\textit{Part~\ref{iv:tail}.}
We claim inductively that the data can be chosen through $n$ with~\eqref{iv:increment} and that every pair satisfying~\eqref{iv:near} satisfies the conclusions and hypotheses used for variations through $n$.
In addition to~\eqref{iv:progress}, we keep for each $i\in\{j,\ldots,n\}$ the estimates
\begin{equation}\label{iv:means}
 \max\big\{\left|\bar v_{[0,\ell_i]}-e_{i+1}\right|,
 \left|\bar v_{[-\ell_i,0]}-e_{i+1}\right|\big\}
 \le \sum_{l=j}^{i-1} S_l^{1/40000}+\tfrac12 S_i^{1/40000}.
\end{equation}
Here the empty sum is zero.
The origin can be any clock crossing.
Take $X_j$ so large that the full series is less than $10^{-4}$ and all estimates below hold.

At $j$ use the line to choose the data.
For every pair with $\LL_{j-1}\le \mu_{j-1}+5h_j$ the global support inequality gives
$\int |v-e_j|^2\le C h_j$.
It yields the required mean on $[-R_j,R_j]$ and the exterior progress for $|s|\ge R_j$ by integration from zero.
Hence Subsections~\ref{iv:fit} and~\ref{iv:matching} apply.

For $n>j$, suppose the induction holds through $n-1$.
For any pair with $\LL_{n-1}\le\mu_{n-1}+5h_n$ we have~\eqref{iv:near} at $n-1$, since $5h_n\le h_{n-1}^3$.
All previous variation estimates therefore apply.
On both sides of zero use~\eqref{iv:prop} from $\ell_{n-1}$ down to any length $r\in[R_n,\ell_{n-1}]$, using $H_{n-1}=1/h_{n-1}$.
The additional error in the two means is bounded by
\begin{equation}\label{iv:interiorgap}
 C\left(S_{n-1}^{1/5000}+\sqrt{h_n/R_n}\right).
\end{equation}
Combining~\eqref{iv:interiorgap} with~\eqref{iv:means} gives a mean on $[-R_n,R_n]$ within $.002$ of $e_n$.
The same estimates give the exterior progress for $|s|\ge R_n$, using~\eqref{iv:progress} at $n-1$ for the larger distances.
Thus Subsection~\ref{iv:older} applies both to a selected older minimizer and to every such pair.
The old minimum is below $2.2T$ by summing~\eqref{iv:increment} at the previous indices.
We may now choose the data as in Subsection~\ref{iv:fit}.
In both cases $n=j$ and $n>j$, a new pair satisfying~\eqref{iv:near} has old excess at most $5h_n$ by~\eqref{iv:increment}.
It therefore satisfies the conclusions of Subsection~\ref{iv:matching}.

We verify~\eqref{iv:means} at the new index.
By Lemma~\ref{ic:main}\ref{ic:iii} the two means differ from $(b(0),\gamma(0),-a(0)e(0))$ by at most $C S_n^{1/10000}$, by Cauchy--Schwarz on each half.
The distance of this direction from $e_{n+1}$ equals that of $p(0)$ from $e_n$.
At $j$ the latter distance is zero.
Otherwise the difference between $p(0)$ and the velocity mean on $[-R_n,R_n]$ is at most $C(\sqrt{h_n/R_n}+R_n S_n^{-1/100})$ by~\eqref{iv:start} and the derivative bound on $p$.
The sum of the last bound and~\eqref{iv:interiorgap} uses at most the remaining half of $S_{n-1}^{1/40000}$, and the new mean error is at most $\tfrac12 S_n^{1/40000}$.
The triangle inequality gives~\eqref{iv:means}.
For $\ell_n\le |s|\le R_n$, integration of $K_t=b\ge .97$ and Lemma~\ref{ic:main}\ref{ic:iv} give
\[
 \sgn(s)t(s)\ge .97|s|- C\sqrt{|s|h_n^2 S_n^{-1/2}}\ge .90|s|.
\]
The interior and exterior estimates give~\eqref{iv:progress} at $n$.
All the estimates for earlier indices remain valid.
The inverse and chord estimates for this enlarged set of indices follow from Subsections~\ref{iv:variations} and~\ref{iv:inverse}, since we have now checked their hypotheses at $n$.

For uniformity, the bounds for the inverse and the first derivatives of the cost in the chosen variations use only compact ranges of the directions, fixed density shapes and the limiting tests~\eqref{iv:test}.
After choosing $A_0$ with these bounds, the other estimates depend only on fixed degrees, fixed derivative orders, those shapes and $A_0$.
In particular the powers of $S_{n-1}^{-1}$ are incurred from the explicit bound on the rounded data and the finite list of forms, independently of the previous constants for higher derivatives of old arcs.
The smallness conditions thus apply simultaneously for large $P$ and then large $X_j$.
Summing~\eqref{iv:increment} gives $\mu-\mu_{n-1}\le4h_n$ and $\mu<2.2T$, as claimed.

\medskip\noindent\textit{Part~\ref{iv:min}.}
Take a minimizing pair of the infinite problem by compactness.
Since $\LL_n\le\mu\le\mu_n+4h_{n+1}\le\mu_n+h_n^3$ on this pair, the induction applies at every index.
Suppose that a scalar error at $n$ is nonzero.
Use the inverse through $n$ of Subsection~\ref{iv:inverse} to decrease its absolute value with derivative $-1$ while making all other derivatives of the signed errors through $n$ zero.
The variations keep the clock fixed and are supported where \(|t|>R_{n+1}/3\).
The adjustment of \(\zeta\) for variations on the left keeps the primitives unchanged near the crossing, as proved in Subsection~\ref{iv:inverse}.
Thus every later reading stays fixed, and the length bound \(3T\) leaves room for these variations.
The one-sided derivative of the remaining cost is bounded in magnitude by $A_0/2$, contradicting minimality.
Hence all errors vanish.

To prove the clock bound, take a Lebesgue point $s\ne0$ of the velocity.
If $R_{n+1}/2\le |s|\le R_n/2$, take an interval of length $m_n'$ from $s$ away from zero.
It remains inside $[-R_n,R_n]$ on the same side in $|t|>R_{n+1}/3$ by~\eqref{iv:progress} at $n+1$.
By Lemma~\ref{ic:main}\ref{ic:iv} its mean clock velocity is at least
\[
 .97-C\sqrt{h_n^2 S_n^{-1/2}/m_n'}\overset{\eqref{iv:radii}}{=}.97-C S_n^{1/8}.
\]
Using~\eqref{iv:prop} with $H_n=S_n/h_n^2$ down to the Lebesgue point costs at most $C S_n^{1/4}$ more.
For $|s|\ge R_j/2$ take an interval of length $R_j/16$ from $s$ on either available side.
It stays in $|t|>R_j/3$ by~\eqref{iv:progress}.
Here the mean is within $C\sqrt{h_j/R_j}$ of $e_j$ by the global support estimate.
Only the cost of changing $\zeta$ enters the chord argument, so~\eqref{iv:prop} with $H=1$ applies to all subintervals, costing $O(R_j)$.
These bounds give $t'\ge.90$ almost everywhere.
Since $|v|\le1/.99$ we have $v_t/|v|>.85$, so $|v|=N(v)=1$.
In particular zero is the unique clock crossing.

\medskip\noindent\textit{Part~\ref{iv:sing}.}
Apply~\eqref{iv:means} to the limiting pair.
Both means of the $x_1$ component have magnitude at least $1/32$ and sign $(-1)^{n+1-j}$.
These are precisely the left and right difference quotients at zero along the lengths $\ell_n$ in arclength.
Neither one-sided derivative exists.
In fact let $p_n$ denote the comparison direction at index $n$ for this minimizing pair and let $v_n$ be $p_n(0)$ with its planar sign reversed.
For every fixed $M>0$,
\[
 \int_{-M}^M |c_*'(\ell_n s)-v_n|^2\,\dd s\longrightarrow0 .
\]
The proof of Lemma~\ref{ic:main}\ref{ic:iii} applies unchanged to $M\ell_n$, since $|s_*|=o(\ell_n)$, $M\ell_n/h_n\to0$ and the bound for $\int|v-K|^2$ is $o(\ell_n)$.
By compactness take a subsequence for each parity on which $v_n$ converges.
The two limits have opposite nonzero first planar components and a positive clock component.
Thus the corresponding rescaled auxiliary curves converge locally uniformly to two distinct parametrized lines.
\end{proof}
\creditB{Carried out the induction with the strengthened near-minimality tolerance and used the two chord lengths to obtain the clock bound for the infinite minimizer.
Proved nondifferentiability on both sides of the crossing.}

\section{Finite observations and the bracket bound}\label{sec:realize}

\subsection{What must be recovered}\label{sub:interface}
\revision{modified}{Reconciled the scale notation in the linear observation equations with the auxiliary construction.}
Use Proposition~\ref{iv:main} with \(\Lambda\in\{10^{10},10^{10}+4,\ldots\}\) and scales $S_n=2^{-X_n}$, $X_{n+1}=P X_n$ with $X_j$ divisible by four, $R_n=S_n^{1/4}$, $h_n=S_n^\Lambda$, $T=16R_j$.
Take $P$ to be a sufficiently large integer.
In particular $S_n,R_n,T$ are dyadic.
The shapes of the probability densities will be chosen in Subsection~\ref{sub:profiles}, independently of the numerical data in the variational problem.

We record the common form of all the scalar conditions.
Write $y=(z,x)$.
Let $F$ be the vector of primitives of the prescribed monomial forms in $y$, with initial value $\zeta$.
Adjoin $1$ and the coordinates of $y$ to the primitive components to form a list $F_1,\ldots,F_{N_F}$ of available expressions.
Every error before multiplication by $1$ or $h_n^{-2}$ is
\begin{equation}\label{eq:target}
 \int g_{n,e}(\epsilon t)\sum_{\ell=1}^{N_F} d_{n,e,\epsilon,\ell}F_\ell\,\dd t,\qquad
 \epsilon\in\{-1,1\}.
\end{equation}
Here $e$ specifies the density and the scalar condition, so the same density can occur in several rows.
Use both signs for the primitive readings and only $\epsilon=1$ for the other rows in~\eqref{iv:data}.
The constant term includes the negative target, because the integral of the signed probability density is one.
At each index the list has fixed finite length.
The numbers $d_{n,e,\epsilon,\ell}$ are multiples of $S_n^{100\Lambda}$ of absolute value at most $S_n^{-1}$.
The forms inside $F$ have no clock dependence.

On the reference path all expressions~\eqref{eq:target} already vanish by Proposition~\ref{iv:main}\ref{iv:min}.
We now encode these countably many equations using finitely many terminal values.
More precisely, for every sufficiently short competitor with this endpoint the projection $\widehat c=(\widehat t,y)$ will have all errors at scale $n$ bounded in sum by $\BB S_n$ whenever $\BB\le C_0h_n$.
The quantity $\BB$ is defined in~\eqref{eq:budgetB} below and $C_0$ can be any fixed constant.
The minimality argument uses only the indicated range.
\creditB{Reduced the endpoint requirements to linear equations for averages of a fixed list of clock-independent primitives.}

\subsection{Equations with independent bracket directions}\label{sub:frame}
\hexrevision{modified}{Traced the squared endpoint conditions, iterated signed primitives and the integral measuring slow clock motion to their sources. Explained why the estimate at a maximum needs only the initial value here.}
\revision{modified}{Retained the metric and the mixed primitives for the standalone proof of the bracket bound.}
We use a finite number of free coordinates $v_i$, including $t,z,x$ and the additional clock coordinates to be specified.
A \emph{state} is obtained by integrating a polynomial one-form in these free coordinates and earlier states against the differentials of the free coordinates.
An \emph{ideal state} is computed by these integrations, starting at its prescribed constant.
Arithmetic in the expressions requires no extra states.
A real expression $Q$ vanishing identically on the prescribed path is \emph{observed} by including the state $\int Q^2\,\dd t$ starting at zero.
Chitour et al.~\cite[p.~2]{ChitourEtAl} trace the use of a square in the endpoint constraint of their example to Liu and Sussmann~\cite{LiuSussmann}.
For each explicitly observed $Q$ also include and observe all its primitives
\begin{equation}\label{eq:mixed}
 Q_i=\int Q\,\dd v_i,\qquad Q_{ik}=\int Q_i\,\dd v_k
\end{equation}
with zero initial values.
We stop after two integrations.
The use of successive signed primitives follows Cavallucci, Le Donne and Nicolussi Golo~\cite[\S1.3]{CLN}.
In~\eqref{eq:mixed} we allow different free coordinates in the two integrations.
All the free coordinates $v_i$ are chosen before adding the following further directions.

For every state $W_j$ with ideal form $\omega_j$ introduce a different free coordinate $c_j$.
Use a common free coordinate $\mathfrak a$ and one more state $\mathfrak A$.
The forms $\omega_j$ have no dependence on $\mathfrak a$, $\mathfrak A$ or the $c_i$.
The horizontal equations and squared speed are
\begin{align}
 \dd W_j &= \omega_j+\mathfrak a^6\,\dd c_j,\qquad
 \dd \mathfrak A=\mathfrak a^2\,\dd t,\label{eq:frame6}\\
 |\dot\Gamma|_\Delta^2
 &=g(t,Z)\dot t^2+\sum_{v_i\ne t}|\dot v_i|^2+
 |\dot{\mathfrak a}|^2+\sum_j|\dot c_j|^2 .\label{eq:metric}
\end{align}
Here $\omega_j$ uses the actual states, and $Z$ is a free complex coordinate of the clock, identified with two real coordinates.
The polynomial $g$ is specified in Subsection~\ref{sub:metric} below and satisfies $.99<g\le1$ in the chosen open set.
The coordinates $\mathfrak a$, $\mathfrak A$ and all $c_j$ are zero on the prescribed path.
We fix the initial and final values of every coordinate to be those of this path.
For a unit-speed competitor of length $L\le3T$ set
\begin{equation}\label{eq:budgetB}
 \BB=\int_0^L(1-2\dot t)_+\,\dd s+
 \int_0^L\left(|\dot{\mathfrak a}|^2+\sum_j|\dot c_j|^2\right)\dd s .
\end{equation}
The first term in~\eqref{eq:budgetB} is the clock defect of Wang and Zelenko~\cite[(9.1)]{WangZelenko2026}.
Thus $\BB\le5L$ and we take $j$ in the scale sequence large enough that $\BB<1$.
Below, state expressions on competitors mean their ideal versions, unless otherwise indicated.

\begin{lemma}\label{lem:weak6}
Every observed expression $Q$ satisfies
\begin{equation}\label{eq:sizeQ}
 \|Q\|_\infty\le C\BB,\qquad \|Q\|_2\le C\BB^{3/2}.
\end{equation}
For an absolutely continuous $K$ with $\dd K=\sum K_i\dd v_i$, each $K_i$ absolutely continuous with $\dd K_i=\sum K_{ik}\dd v_k$, put
$\|K\|_{[2]}=\max\{\|K\|_\infty,\max_i\|K_i\|_\infty,\max_{i,k}\|K_{ik}\|_\infty\}$ for this representation.
Then, for each explicitly observed $Q$,
\begin{equation}\label{eq:weak6}
 \left|\int K Q\,\dd v_i\right|\le C\|K\|_{[2]}\BB^{7/2}.
\end{equation}
\end{lemma}
\begin{proof}
From the endpoint of $\mathfrak A$ we have $\int \mathfrak a^2\,\dd s\le\BB\|\mathfrak a\|_\infty^2$.
Integrating the derivative of $|\mathfrak a|^3$ from the initial endpoint gives $\|\mathfrak a\|_\infty\le3\BB$.
The total variation of each added term is at most
$\|\mathfrak a\|_\infty^5\|\mathfrak a\|_2\|\dot c_j\|_2\le C\BB^7$.
Induction over the finite list of forms shows that actual and ideal states differ by at most $C\BB^7$ uniformly.
Here the initial constants are uniformly bounded and all coordinates stay bounded by induction, since the original free speeds are bounded by $1.01$.
In particular ideal terminal values agree with the prescribed ones to $C\BB^7$.

For $H=Q,Q_i,Q_{ik}$ we obtain
\begin{equation*}
 \|H\|_2^2\le\BB\|H\|_\infty^2+C\BB^7,\qquad
 \|H\|_\infty^3\le3\Lip(H)\|H\|_2^2 .
\end{equation*}
The second inequality is a variant of~\cite[Lemma~2.7]{CLN} with $p=2$ in which only $H(0)=0$ is required.
Indeed, integrate $\big|(|H|^3)'\big|\le3\Lip(H)|H|^2$ from $0$ to a point where $|H|$ attains its maximum.
For $d\in\{0,1,2\}$ appended integrations, induction gives $\Lip(H)\le C\BB^d$, then $\|H\|_\infty\le C\BB^{d+1}$ and $\|H\|_2\le C\BB^{d+3/2}$, using $(7+d)/3\ge d+1$ if the additive term dominates.
Integration by parts twice proves~\eqref{eq:weak6}, since the boundary terms use the $O(\BB^7)$ terminal values in~\eqref{eq:mixed} and the remaining integrals use $\|Q_{ik}\|_1\le C\BB^{7/2}$.
\end{proof}
Products obey the usual differential rules in this testing norm.
We may use primitives with a variable upper or lower limit when their differential coefficients have the indicated bounds.
The estimates use no derivatives of the velocities.
\creditB{Adapted the mixed-primitive estimate to the new metric and specified the independent directions that bound the step.}

\subsection{A clock and the shapes of the densities}\label{sub:profiles}
\revision{modified}{Renamed the density intervals $J_{f,l}$ to avoid using $J_0$ for two disjoint intervals.}
\revision{modified}{Specified reuse of one pair of coordinates per density type for every relevant row and both signs.}
Use $Z_*(t)=|t|^4\exp(i\Omega\log|t|)$ for $t\ne0$, $Z_*(0)=0$, where $\Omega=2\pi/\log 2$.
For each of a finite list of open intervals $J$ with closure in $(1,2)$, define
\begin{equation}\label{eq:lambda6}
 \lambda_J(t,Z)=t^2(\operatorname{Re}(e^{-i\theta_J} Z)-d_Jt^4),
 \qquad b_J=\lambda_J^{12}.
\end{equation}
Choose $\theta_J$ to be the midpoint of $\Omega\log J$ and $d_J$ the cosine of its half-length.
For any clock expression a star denotes evaluation on the reference graph.
Thus $\lambda_{J,*}>0$ exactly when $|t|\in2^{-\nu}J$ for an integer $\nu$.
Its zeros away from zero are simple.
On any such interval the positive powers of $\lambda_{J,*}$ have connected superlevel sets.
Indeed $\log(\cos u-d_J)$ has negative second derivative wherever $\cos u>d_J$, so the logarithm of $\lambda_{J,*}$ is strictly concave in $\log|t|$ there.

For a given $J$, a pair of real free coordinates $(A,C)$ has prescribed values either $(b_{J,*},0)$ or $(0,b_{J,*})$ on each positive interval.
These choices represent a bit, respectively one or zero.
On negative intervals use $(0,b_{J,*})$, and at zeros use $(0,0)$.
The prescribed assignment is the same on the two reflected intervals.
Several pairs can use the same $J$.
We also use a single pair $H_+,H_-$ with prescribed values $(t_+^{12},(-t)_+^{12})$, corresponding to $b=t^{12}$.
All prescribed components are $C^3$ on a neighborhood of zero, since $b_{J,*}$ is $O(|t|^{72})$, its derivatives through order three lose at most the corresponding powers of $|t|$, and the components meet at zeros of order twelve.

Use disjoint closed phase intervals, meaning that the closures of the following $J$ are pairwise disjoint.
\begin{enumerate}
 \item Reserve $J_0\Subset(1.01,1.05)$ for numerical data.
 \item For the density $g_n$ take one $J\Subset(1.1,1.2)$, with bit one exactly at $S_n J$ for all $n$.
 \item For $k_n$ take one $J\Subset(1.6,1.8)$, with bit one at $2S_n J$.
 \item For the $m+1$ densities $f_{n,l}$ take ordered disjoint $J_{f,l}\Subset(1.25,1.55)$, with bit one at $(R_n/8)J_{f,l}$.
\end{enumerate}
For each density type use a single coordinate pair, shared by all rows and both signs using that density.
Set all unspecified bits to zero.
The support intervals are disjoint across scales for large $X_j$.
On each prescribed positive window $rJ$, with $r=S_n,2S_n$ or $R_n/8$, take the density proportional to
\begin{equation}\label{eq:profile6}
 t^{512} b_{J,*}^8 t^{48},\qquad t\in rJ ,
\end{equation}
and zero elsewhere.
Its mass before normalization is a positive constant times $r^{1137}$ by dyadic homogeneity.
It vanishes to order $96$ at each edge, so the square root of the tail integral of the normalized inner density satisfies~\eqref{iv:weight}.
In fact near the right edge the tail is comparable to the rescaled distance to the edge raised to power $97$, and its derivative in the rescaled variable is bounded by a constant times the distance raised to power $96$.
The construction specifies all the fixed shapes before applying Proposition~\ref{iv:main}.
\creditB{Chose disjoint clock intervals allowing finitely many averages with independent scale positions, and verified the regularity of their weights.}

\subsection{An exact speed on the reference clock}\label{sub:metric}
\revision{modified}{Integrated the construction of the polynomial speed into the degree-six example.}
For $Z_*$ and the finitely many pairs of Subsection~\ref{sub:profiles}, put $G_*=(Z_*,(b_*))$, counting one real component per pair, including the pair for the sign of $t$.
Here $Z_*$ counts as two real components.
The derivative of a prescribed pair has squared norm $(b_*')^2$ regardless of its bits.
For $b=b_J$ define the polynomial
\begin{equation*}
 D_b(t,Z)=\partial_t b+\partial_Z b\big[(4+i\Omega)Z/t\big]
\end{equation*}
using the real differential in $Z$.
The power of $t$ in~\eqref{eq:lambda6} cancels the displayed denominator.
For $b=t^{12}$ take $D_b=12t^{11}$.
Set
\begin{equation}\label{eq:compmetric}
 g(t,Z)=1-(16+\Omega^2)t^6-\sum_b D_b(t,Z)^2 .
\end{equation}
Use an open product neighborhood in $(t,Z)$ where $g>.99$, with the other coordinates unrestricted.
The number of pairs, including all the pairs in Subsection~\ref{sub:store} below, is finite and independent of $X_j$.
Consequently $X_j$ can be chosen large enough that the entire reference arc lies here.
Along the reference clock $g_*+|G_*'|^2=1$.
Thus the lift obtained by integrating~\eqref{eq:frame6} with $\mathfrak a=c_j=0$ for every $j$ preserves the speed of the variational minimizer exactly.

Use the observation rule~\eqref{eq:mixed} for the ideal expressions
\begin{equation}\label{eq:obsclock}
 Q=\int(t\,\dd Z-(4+i\Omega) Z\,\dd t),\qquad
 P_b=A+C-b(t,Z),\qquad H_b=AC .
\end{equation}
For the sign pair replace $A,C$ by $H_+,H_-$.
We use real and imaginary parts separately.
All expressions in~\eqref{eq:obsclock} vanish identically on the prescribed path.
\creditB{Constructed the polynomial metric cancelling the clock cost independently of the stored bits and specified its observations.}

\subsection{Recovery of the phase}\label{sub:phaserec}
\revision{modified}{Retained the phase estimates for the realization of the second example.}
For a competitor with the prescribed clock endpoints and the observations~\eqref{eq:obsclock}, put $u=|t|$ and $\Delta Z=Z-Z_*(t)$.
The total backward variation of the clock is at most $\BB/2$.
For a clock interval of length $a$ the time in its preimage is at most $2a+\BB$, by integrating $1\le2\dot t+(1-2\dot t)_+$ and using the chain rule for a primitive of its indicator.
For $u\ge\BB$, $u>0$, one has
\begin{equation}\label{eq:dZ}
 |\Delta Z|\le C\left(u^{-1}|Q|+u^{-3/2}\BB^{3/2}\right).
\end{equation}
In fact
\begin{equation}\label{eq:phaseeq}
 \dd(\Delta Z/Z_*)=(tZ_*)^{-1}\dd Q .
\end{equation}
Integrate towards the final endpoint when $t>0$ and towards the initial endpoint when $t<0$.
On that part of the path the sign stays fixed and $|t|$ stays above half its starting magnitude.
Integration by parts in $Q$ gives a local term $Q/t$, a boundary term bounded by $Cu^{-1}\BB^7$, and an integral bounded by
$Cu^4\|Q\|_2\,u^{-11/2}$, since $(1/(t Z_*))'=O(u^{-6})$ and the time estimate gives the $L^2$ bound by dyadic summation.
Summing the three bounds gives~\eqref{eq:dZ}.

For $\delta\in(0,1)$ with $\delta\ge4\BB$, we obtain the estimates
\begin{align}
 \|\Delta Z\|_{\infty,u\ge\delta}&\le C\delta^{-2}\BB,\qquad
 \|\Delta Z\|_{2,u\ge\delta}\le C\delta^{-2}\BB^{3/2},\label{eq:cutsize}\\
 \left|\int K\,\Delta Z\,\dd v_i\right|
 &\le C\delta^{-20}\|K\|_{[2]}\BB^{7/2}
 \qquad (K=0\text{ on } u<\delta).\label{eq:cutweak}
\end{align}
For~\eqref{eq:cutweak} split the test by sign with smooth cutoffs of width $\delta/2$.
The local term after integration by parts in~\eqref{eq:phaseeq} uses~\eqref{eq:weak6} with coefficient $K/t$.
For the positive sign the nonlocal integral is, up to sign,
\begin{equation*}
 \int Q(s)\,(1/(t Z_*))'(s)
   \left(\int_0^s K Z_*\,\dd v_i\right)\dd t(s),
\end{equation*}
where the prime is differentiation in the clock variable.
For the negative sign use the integral from $s$ to $L$.
The inner integral vanishes until the clock reaches the support in the relevant direction.
The outside coefficient can therefore be cut off below $\delta/2$ in magnitude.
Two derivatives of the rational coefficient cost at most $C\delta^{-8}$, and the derivatives of the cutoffs and inner primitive fit the stated bound.
The boundary term uses the $O(\BB^7)$ endpoint estimate.
The integral and boundary estimates give~\eqref{eq:cutweak}.
\creditB{Proved strong and weak clock estimates on either side without assuming a unique crossing.}

\subsection{A projection which pays for the errors}\label{sub:project6}
\revision{modified}{Specified the limiting case of a zero clock and zero budget in the projection estimates.}
For the clock coordinates of Subsection~\ref{sub:profiles}, let $G$ consist of $Z$ and the radii $\sqrt{A^2+C^2}$ of all the pairs.
Use
\begin{equation}\label{eq:hat6}
 \widehat t=t+G_*'(t)\cdot(G-G_*(t)),\qquad \widehat c=(\widehat t,y).
\end{equation}
Taking radii does not increase the Euclidean speed in the pairs.
This projection preserves the two clock endpoints and all components of $y$.
\begin{lemma}\label{lem:length6}
There is a constant $\kappa>0$ independent of the scale index $j$ such that
\begin{equation}\label{eq:length6}
 \int N(\dd\widehat c)\le L-\kappa\BB+C\BB^{9/8},\qquad
 |\widehat t-t|\le C\BB^{3/4}.
\end{equation}
\end{lemma}
\begin{proof}
Write $\Delta G=G-G_*$ and put $e=|Q|+\sum_b(|P_b|+|H_b|)+\BB^{3/2}$.
On $u=|t|\ge\BB$, $u>0$, one has
\begin{equation*}
 |A^2+C^2-b_*^2|\le Ce .
\end{equation*}
In fact $A^2+C^2=(b(t,Z)+P_b)^2-2H_b$, and $\partial_Z b_J=O(u^{24})$ for bounded $Z$, so~\eqref{eq:dZ} suffices.
For $b_*>0$ it follows that
\begin{equation*}
 |\sqrt{A^2+C^2}-b_*|\le C\min\{e^{1/2},e/b_*\}
 \le Ce^{3/4}b_*^{-1/2}.
\end{equation*}
Since $|b_*'|+|b_*''|\le C b_*^{4/5}$ for every pair, the preceding estimate bounds the contributions of all pairs to $|G_*'\cdot\Delta G|+|G_*''\cdot\Delta G|$ by $Ce^{3/4}$.
The $Z$ components contribute at most $Ce$ by~\eqref{eq:dZ} and $|Z_*'|+|Z_*''|\le Cu^2$.
Furthermore $|g(t,Z)-g_*|\le Ce$ since $\partial_Z g=O(u^2)$ for bounded $Z$ by~\eqref{eq:compmetric}.
On $u<\BB$ all three estimates may instead use $C\BB^2$ by boundedness of the coordinates.
At \(u=\BB=0\) the three contributions vanish since \(G_*'(0)=G_*''(0)=0\) and \(g(0,Z)=1\).
By~\eqref{eq:sizeQ} we have $\|e\|_\infty\le C\BB$ and $\|e\|_2\le C\BB^{3/2}$, proving the displacement estimate and
\begin{equation*}
 \int\big(|G_*''\cdot\Delta G|+|g(t,Z)-g_*|\big)\,\dd s\le C\BB^{9/8}.
\end{equation*}
Differentiation gives $\widehat t'=g_*\dot t+G_*'\cdot\dot G+(G_*''\cdot\Delta G)\dot t$.
The vector $V=(g_*\dot t+G_*'\cdot\dot G,\dot y)$ has squared norm at most
\begin{equation*}
 1-|\dot{\mathfrak a}|^2-\sum_j|\dot c_j|^2+C|g(t,Z)-g_*|
\end{equation*}
by Cauchy--Schwarz with $g_*+|G_*'|^2=1$.
Where $\dot t<1/2$ its first entry is at most $.6$ for large $X_j$.
Then either $|V|\le.8$ or $N(V)=(1-\eps)|V|$.
Averaging this bound with $N(V)\le |V|\le(1+|V|^2)/2$ gives the two savings in~\eqref{eq:budgetB}, since $(1-2\dot t)_+\le4$.
Use the Lipschitz property of $N$ for the last differentiated term and integrate.
\end{proof}
\creditB{Proved that the projected length pays simultaneously for clock reversals and the independent extra controls.}

\section{Encoding the same data on both sides}\label{sec:digits}
\subsection{Determining a bit by two signed integrals}\label{sub:bits}
\revision{modified}{Stated the conclusion for complete lobes of both signs, as proved by the two signed integrals.}
Use a pair of Subsection~\ref{sub:profiles} with interval $J$, excluding the sign pair.
We call each interval $2^{-\nu}J$ a positive lobe in the radius $u=|t|$.
The negative lobes are the open intervals of $\lambda_{J,*}<0$ between consecutive positive lobes.
The signs in this definition refer to $\lambda_{J,*}$.
A lobe has two copies on the two sides of the clock.
For this pair include the two states
\begin{equation}\label{eq:code6}
 \int t^{20000-576} A^8\,\dd t,\qquad
 \int t^{20000-576-6}\lambda_J(t,Z) A^8\,\dd t .
\end{equation}
Their terminal values are prescribed by the reference path.
These states need no observations of their own.

\begin{lemma}\label{lem:bit6}
Suppose $\BB\le C_0 h_j$ with $C_0$ fixed.
Fix \(p\in\{80000,80001,\ldots\}\).
For every $K$ as in Lemma~\ref{lem:weak6},
\begin{equation}\label{eq:codetest6}
 \left|\int K t^{p-1-576}(A^8-A_*^8)\,\dd t\right|
 \le C_p\|K\|_{[2]}\BB^{7/2}.
\end{equation}
Moreover, on each complete lobe of either sign in \((0,T)\) of size \(r=2^{-\nu}\) with \(r^{20001}>C\BB^{7/2}\), the bit of the competitor away from the zeros, defined in the proof, agrees with the prescribed bit on both sides of the clock.
Here the positive lobe of size \(r\) is \(rJ\) and the negative lobe of size \(r\) extends from the end of \(rJ\) to the start of \(2rJ\).
\end{lemma}

\begin{proof}
First assume $\BB>0$ and set $\delta=\BB^{1/1000}$.
Denote by $\er$ the vector comprising $\Delta Z$ and the residuals $P_b,H_b$ of all pairs.
On $u\ge\delta/4$,
\begin{equation}\label{eq:taylornorm}
 \|\er\|_\infty\le C\delta^{-2}\BB,\qquad
 \|\er\|_2\le C\delta^{-2}\BB^{3/2}.
\end{equation}
Use provisional bits on each complete lobe on each side, allowing also a bit on the negative lobes.
Write $b_*=b_{J,*}$ and $E_0=C_1\delta^{-2}\BB$ with a fixed large $C_1$.
On the set $b_*^2>E_0$, $u\ge\delta/4$, we have $A+C=b_*+O(\delta^{-2}\BB)$ and $|AC|\le C\BB$.
Thus $(A-C)^2=(A+C)^2-4AC$ is strictly positive there.
In each lobe all visits to $b_*^2>2E_0$ on the same side and $u\ge\delta/2$ have the same choice of the larger component.
Indeed the superlevel intervals are connected also for negative lobes, by the concavity argument of Subsection~\ref{sub:profiles} applied to the opposite cosine.
All intervening clock values lie between the two visited ones up to $\BB/2$ at either end, and $b_*^2$ has bounded derivative.
Hence the intervening times remain above the first threshold.
Take bit one if $A$ is the larger root and zero otherwise.
If there are no such visits the choice is arbitrary.
The partial negative lobes cut by the two endpoints have bit zero, since the prescribed endpoint has $A=0$ and $b_*$ is bounded below there by a fixed multiple of $T^{72}$.
Here we used that $T$ is dyadic, $T^{144}\gg E_0$ by the hypothesis on $\BB$, and any overshoot of the endpoints is at most $\BB/2$.
Assign arbitrary bits to the remaining smaller lobes, retaining a single choice per lobe on each side.
Write $\widetilde A_*$ for the resulting function of $t$.

On $b_*^2>2E_0$ the two possible eighth powers are
\begin{equation*}
 \left(\frac{v\pm\sqrt{v^2-4H_b}}2\right)^8,\qquad v=b(t,Z)+P_b.
\end{equation*}
Expand in $\er$ through degree two at $(v,H_b)=(b_*,0)$.
The constant term is $\widetilde A_*^8$.
For the smaller root the linear and quadratic terms are zero.
For the larger root the coefficients before substitution are multiples of $b_*^{8-i-2k}$ for $i$ derivatives in $v$ and $k$ in $H_b$.
The powers follow by scaling $(v,H_b)$ by $(b_*,b_*^2)$.
All third derivatives are bounded on the segment of expansion, since $i+2k\le6$ and the normalized discriminant stays bounded below.
After substituting the polynomial $b(t,Z)$, the coefficients through order two have bounded derivatives through order two in $t$, including at switches because $b_*$ vanishes to order twelve.
On $b_*^2\le2E_0$ the actual eighth power and every Taylor term are $O(E_0^4)$ by $|v|\le C\sqrt{E_0}$ and $|H_b|\le E_0$.
Consequently the integrated remainder on $u\ge\delta$ is at most
\begin{equation}\label{eq:rembit}
 C\big(\delta^{-6}\BB^4+\delta^{-8}\BB^4\big)\le C\BB^{7/2},
\end{equation}
by~\eqref{eq:taylornorm}.
All estimates also apply after multiplying by $\lambda_J(t,Z)$ and expanding this polynomial, whose constant term is $\lambda_{J,*}$.

Multiply by a smooth cutoff zero below $\delta$ and one above $2\delta$ in $u$.
Each integral of a linear or quadratic error term times $K$ and the indicated power of $t$ is bounded by $C_p\|K\|_{[2]}\BB^{7/2}$ by~\eqref{eq:weak6} and~\eqref{eq:cutweak}.
For a quadratic product include one factor in the coefficient, since $\er$ has bounded differential coefficients through order two.
Here the factor $\delta^{-20}$ of~\eqref{eq:cutweak} can be removed by applying that estimate separately on dyadic annuli with a smooth partition of unity.
On $u\asymp r$ the power of $t$ has exponent at least $19418$ even in~\eqref{eq:code6}, so the two coefficient derivatives and the partition cost at most $C_p r^{19416}$.
The resulting series in $r^{19416-20}$ converges uniformly.
For $u<2\delta$ the original weighted integrands cost $O(\delta^{19418})$ by boundedness.
Summing the estimates proves~\eqref{eq:codetest6} for provisional bits, and the corresponding two estimates for~\eqref{eq:code6} with $K=1$ and $\lambda_J$ replaced on the ideal side by $\lambda_{J,*}$.

For provisional bits the latter two integrands depend only on $t$, so their signed integrals do not depend on reversals.
On a complete lobe with bit one the two integrals form the vector $r^{20001}v_\pm$, where $r=2^{-\nu}$ and the sign refers to the type of lobe.
For the negative lobe use the interval from the end of $rJ$ to the start of $2rJ$.
The two fixed vectors are independent since their first components are positive and their second components have opposite signs.
The prescribed endpoint of each state~\eqref{eq:code6} fixes the ideal terminal value to $O(\BB^7)$.
Inverting this two by two matrix bounds the discrepancy in each scalar series by $C\BB^{7/2}$.
The digits are sums of two bits, hence belong to $\{0,1,2\}$.
At a largest radius $r$ where the sum differs, smaller radii can account for at most $2r^{20001}/(2^{20001}-1)$.
Thus every disagreement has $r^{20001}\le C\BB^{7/2}$.
Since the prescribed sum is zero or two, agreement of the sum forces agreement separately on both sides.
To change from provisional to prescribed bits in~\eqref{eq:codetest6}, bound the error by $C_p\|K\|_\infty r_{\max}^{p-1}$ using the time bound $L\le1$ and $b_*=O(u^{72})$, where $r_{\max}$ is the largest disagreeing radius of either kind.
The resulting bound is sufficient since $p-1>20001$.
When $\BB=0$ the clock is increasing, all residuals vanish, and~\eqref{eq:phaseeq} gives $Z=Z_*$ on either side.
The two root choices are constant on each lobe by continuity, and the same series argument gives exact agreement.
\end{proof}
\creditB{Separated the two types of lobes with two polynomial integrals and proved simultaneous recovery of the bits on both sides, including small-scale tails.}

\subsection{Recovering many digits without a large denominator}\label{sub:store}
\revision{modified}{Updated the precision and residue bounds to use the new exponent notation.}
Let $d_n$ be any sequence of the individual coefficients in~\eqref{eq:target}, with
$|d_n|\le S_n^{-1}$ and $d_n\in S_n^{100\Lambda}\mathbb Z$.
We construct an expression $D_d$ in finitely many states.
Write $\mathfrak c=200000$.
Its reference value will satisfy
\begin{equation}\label{eq:plateau}
 D_{d,*}(t)=S_n^{\mathfrak c}d_n\qquad
 \text{for } S_n/2\le |t|\le R_n/2 .
\end{equation}
This interval in the radius includes all three kinds of measurement at index $n$.

Use pairs with the fixed interval $J_0$ of Subsection~\ref{sub:profiles}.
For \(p\in\{80000,80002,\ldots\}\), let \(c_p\) be the reciprocal of
$\int_{J_0}t^{p-1-576} b_{J_0,*}^8\,\dd t$.
Thus the normalized integral over $2^{-\nu}J_0$ with bit one equals $2^{-p\nu}$.
Take a pair of such bits, meaning two separate pairs of free coordinates with first components $A_1,A_2$.
Use the ideal primitive of
\begin{equation}\label{eq:paircode}
 c_p t^{p-1-576}A_1^8\,\dd t
 -c_{8p} t^{8p-1-576} A_2^8\,\dd t .
\end{equation}
The reference primitive from zero is even.
Initialize the state at $-T$ with its reference value there, including if a lobe lies outside the path.

For a binary digit $2^{-l}$ of $S_n^{\mathfrak c}|d_n|$ in its terminating expansion, we have
\begin{equation}\label{eq:digitbounds}
 (\mathfrak c-1)X_n\le l\le(\mathfrak c+100\Lambda)X_n .
\end{equation}
Choose an even integer $p$ nearest to $8l/(11X_n)$, and put
\begin{equation*}
 \nu=8\lfloor l/(8p)\rfloor,\qquad b=l-p\nu\in\{0,\ldots,8p-1\}.
\end{equation*}
By~\eqref{eq:digitbounds} we have $80000\le p\le\mathfrak c+100\Lambda$ and $1.25X_n<\nu<1.5X_n$ for large $X_j$.
In fact $l/p$ differs from $11X_n/8$ by at most $11X_n/(8p)$, and the rounding down costs less than eight.
Use a separate copy of~\eqref{eq:paircode} for each $p,b$ and each sign of $d_n$, with multiplier $\sgn(d_n)2^{-b}$.
The bit is placed at index $\nu$ of the first pair and $\nu/8$ of the second.
All unused bits are zero.
There is no collision since for fixed $p,b$ the index determines $l$, and the ranges of $\nu$ are disjoint at different scales.
The integral from zero contributed by this digit between the two lobes is exactly $\sgn(d_n)2^{-l}$.
It vanishes both below and above them by cancellation.
The first lobe ends before $S_n/2$, and the second starts after $R_n/2$ since $\nu/8<3X_n/16$.
All other scales have both lobes on the same side of the range~\eqref{eq:plateau}, by the choice of $P$.
Summing these finitely many weighted primitives proves~\eqref{eq:plateau}.
Varying the exponent $p$ with the significance of a digit keeps the common power $\mathfrak c$ independent of the desired precision $100\Lambda$.

For any competitor in Lemma~\ref{lem:bit6} this construction gives
\begin{equation}\label{eq:codeweak}
 \left|\int K\,(D_d-D_{d,*}(t))\,\dd t\right|
 \le C\|K\|_{[2]}\BB^{7/2}.
\end{equation}
Indeed, by the chain rule, \(D_d-D_{d,*}(t)\) is the primitive from the initial endpoint of the difference between the integrands in~\eqref{eq:paircode} and their prescribed values at \(t\).
The identity holds even when the clock reverses direction.
Interchanging the order of integration gives the tests in~\eqref{eq:codetest6} with coefficient $\int_s^L K\,\dd t$ of testing norm at most $C\|K\|_{[2]}$.
All sums are finite and all associated constants are uniform in $X_j$ and the selected digits.
\creditB{Adapted the paired integrals from the earlier interior construction by varying their powers and grouping binary digits by residue. This keeps the normalization loss small enough for degree six.}

\section{The comparison with arbitrary horizontal paths}\label{sec:last}
\subsection{Imposing all equations on both sides}\label{sub:meters}
\revision{modified}{Connected the common pairs to the data for the two sides of the clock.}
For each row and sign in~\eqref{eq:target} let $(A,C)$ be the pair for its density and let $D_\ell$ be the state expression of Subsection~\ref{sub:store} for the sequence $d_{n,e,\epsilon,\ell}$.
Here $C$ denotes a coordinate when it occurs in a product with the new state.
Set the initial values of the monomial primitives to $\zeta_*$ of Proposition~\ref{iv:main}.
Include the state and the observation
\begin{equation}\label{eq:meter6}
 M=\int t^{512} A^8 H_\epsilon^4\sum_{\ell=1}^{N_F} D_\ell F_\ell\,\dd t,\qquad
 CM\ \text{observed}.
\end{equation}
The state starts at zero.
On the reference path the integrand vanishes outside the prescribed windows on the indicated side.
Its integral over every complete window is zero by~\eqref{eq:profile6},~\eqref{eq:plateau} and the zero errors in Proposition~\ref{iv:main}\ref{iv:min}.
The sum over countably many windows is legitimate by boundedness and finite length.
Consequently $M$ is zero off those windows and $C$ is zero on them.
Hence the observed product \(CM\) vanishes along the reference path.
There is one such construction per row and sign, independent of the scale index.
All powers in the state equations are nonnegative integers.
The level of a state as an iterated integral has no role in the bracket bound, since every integration has its own direction in~\eqref{eq:frame6}.
\creditB{Combined the common binary data and the signed observations to impose the required equations at positive and negative clock values.}

\subsection{Localizing an observation}\label{sub:local6}
\revision{modified}{Used the assertion for negative lobes explicitly and updated the exponent.}
Fix an index $n$, a row, a side $\epsilon$ and the corresponding window $\epsilon rJ$ of Subsection~\ref{sub:profiles}.
Let $S=S_n$, $h=h_n$, $R=R_n$, and suppose $\BB\le C_0 h$.
Write $f_*(t)=t^{560} b_{J,*}^8$ on that signed window and zero elsewhere, and let $m_r=\int f_*(t)\,\dd t\asymp r^{1137}$.
Take a smooth cutoff $\chi$ equal to one in a neighborhood of the closed window and zero outside a slightly larger interval.
Use a fixed rescaled shape, with derivatives of order $i$ bounded by $C_i r^{-i}$.
Its support is in $S/2<|t|<R/2$, avoids all other phase intervals and their endpoints, and meets no other positive lobe of this pair.
The two transition regions of $\chi$ lie strictly inside the adjacent negative lobes.
Such choices follow from the disjoint closed intervals of Subsection~\ref{sub:profiles}, using dyadic rescaling.
On this support, $|t|\asymp r$ and $r\ge cS$.

\begin{lemma}\label{lem:local6}
For the ideal expressions in~\eqref{eq:meter6}, one has
\begin{equation}\label{eq:av6}
 \left|m_r^{-1}\int f_*(t)\sum_\ell d_{n,e,\epsilon,\ell}F_\ell\,\dd t\right|
 \le C S^{-10^6}\BB^{7/2}.
\end{equation}
\end{lemma}
\begin{proof}
On the support of $\chi'$ the coordinate $C$ of the pair has $|C|\ge c r^{72}$.
Indeed $b_{J,*}\ge c r^{72}$ there and the correct bit is zero on the adjacent negative lobes by Lemma~\ref{lem:bit6}.
The threshold there is smaller than $c r^{144}$ because $\BB\le C_0 S^\Lambda$.
Integration by parts and Lemma~\ref{lem:weak6} give
\begin{equation}\label{eq:cm}
 \left|\int\chi\,\dd M\right|=\left|\int(\chi'/C)\,CM\,\dd t\right|
 \le C S^{-1000}\BB^{7/2}.
\end{equation}
The reciprocal is used only where it is defined and may be smoothly cut off below half the indicated lower bound.
The testing norm is bounded by $CS^{-1000}$ since two derivatives require at most three factors of the reciprocal and three derivatives of $\chi$.

On the left of~\eqref{eq:cm}, substitute~\eqref{eq:meter6} and replace \(D_\ell\) by \(S^{\mathfrak c}d_{n,e,\epsilon,\ell}\).
Equations~\eqref{eq:plateau} and~\eqref{eq:codeweak} apply with $K=\chi t^{512} A^8 H_\epsilon^4 F_\ell$ of testing norm at most $C S^{-2}$.
All ideal monomial primitives have uniformly bounded differential coefficients of order at most two because their integrands are fixed polynomials in $y$.

We next replace $\chi t^{512} A^8 H_\epsilon^4$ by $f_*(t)$.
For $u\asymp r$ the vector $\er=(\Delta Z,(P_b,H_b)_b)$ satisfies
\begin{equation}\label{eq:localerr}
 \|\er\|_\infty\le C S^{-2}\BB,\quad
 \|\er\|_2\le C S^{-2}\BB^{3/2},\quad
 \int|\er|^3\,\dd s\le C S^{-6}\BB^4
\end{equation}
on the preimage of the support by~\eqref{eq:cutsize} and~\eqref{eq:sizeQ}.
Each component has bounded differential coefficients through order two.
A linear or quadratic monomial in $\er$ integrated against $\dd v_i$ with coefficient $K$ supported there costs at most
\begin{equation}\label{eq:linlocal}
 C S^{-20}\|K\|_{[2]}\BB^{7/2}
\end{equation}
by~\eqref{eq:weak6} and~\eqref{eq:cutweak}, absorbing one factor into the coefficient for quadratic terms.

Use the Taylor expansion of $A^8$ from Lemma~\ref{lem:bit6}.
Here the provisional bits are the prescribed ones on the entire interval, and we may take $E_0=C S^{-2}\BB$ in that proof.
The superlevel argument applies with this threshold since the lobe is of size comparable to $r$ and the larger-root choice agrees at its maximum.
The factor $H_\epsilon^4$ on this side uses the larger root with $b_*=t^{12}$.
Indeed, move towards the endpoint of the same sign.
The radius stays above $c r$ by the bound on backward variation.
The discriminant stays strictly positive by~\eqref{eq:obsclock} and~\eqref{eq:sizeQ}, and the endpoint fixes the choice.
The same expansion through degree two applies to that fourth power, with third derivatives bounded by $C S^{-1000}$ since $|t|^{12}\ge cS^{12}$.
Consequently the constant term in the product is $f_*$, its linear and quadratic coefficients have two derivative bounds at most $CS^{-2000}$, and its integrated remainder costs at most $CS^{-2000}\BB^4$ by~\eqref{eq:localerr} and the small-root-region estimate in~\eqref{eq:rembit}.
Use~\eqref{eq:linlocal} with the additional factor $F_\ell$.
These replacements, followed by division by $S^{\mathfrak c}m_r$, give~\eqref{eq:av6} since $\mathfrak c=200000$, $m_r\ge cS^{1137}$ and $|d_{n,e,\epsilon,\ell}|\le S^{-1}$.
\end{proof}
\creditB{Recovered each linear equation without inverting a matrix of high moments, including localization at the two sides of the join.}

\subsection{Moving the window to the projected clock}\label{sub:proj6}
\revision{modified}{Retained the comparison of the two clocks and the bound at exceptional radii.}
Use the hypotheses and notation of Lemma~\ref{lem:local6}, and let $f(t)=f_*(t)/m_r$.
For a listed expression $F_\ell$ the same function of the path parameter occurs before and after projection~\eqref{eq:hat6}, since $y$ is unchanged.

\begin{lemma}\label{lem:move6}
For every such expression,
\begin{equation}\label{eq:move6}
 \left|\int F_\ell\big(f(\widehat t)\,\dd\widehat t-f(t)\,\dd t\big)\right|
 \le CS^{-10^6}\BB^{7/2}.
\end{equation}
\end{lemma}
\begin{proof}
Take a primitive $\Phi$ of $f$.
The integral is $-\int(\Phi(\widehat t)-\Phi(t))\,\dd F_\ell$ by the common endpoints.
By~\eqref{eq:length6}, $|\widehat t-t|=o(S)$, so this difference is supported where $\chi=1$.
Put $v=G_*'\cdot\Delta G$ and use
\begin{equation}\label{eq:projexp}
 \Phi(t+v)-\Phi(t)=f(t)v+\tfrac12 f'(t)v^2+O(S^{-3}|v|^3).
\end{equation}
The remainder bound follows by rescaling the fixed densities.
We detail the expansion in the errors $\er$ of~\eqref{eq:localerr} because a radius vanishes at each edge of the window.

For a pair with reference radius $b_*$, write
\begin{equation*}
 \sqrt{A^2+C^2}=\sqrt{b_*^2+E_b},\qquad
 E_b=(b(t,Z)+P_b)^2-2H_b-b_*^2 .
\end{equation*}
This last expression is polynomial in $\er$ with zero constant term and coefficients bounded in $C^2$.
Except for the window pair, every $b_*$ on the support is at least $c S^{72}$ by the separation of the phase intervals.
For these radii the Taylor expansion to order two in $\er$ has coefficients with two derivative bounds and third-order remainder constant at most $CS^{-2000}$.
The bounds follow by differentiating the square root at most five times, since its argument stays above $c S^{144}$ on the segment of expansion by~\eqref{eq:localerr}.
The $Z$ terms in $v$ are linear.

Write $b_*=B_*$ for the exceptional radius.
Its contribution to $v$ is
$B_*'(\sqrt{B_*^2+E_b}-B_*)$.
Since $|B_*'|\le C B_*^{11/12}$, we have
\begin{equation*}
 |B_*'(\sqrt{B_*^2+E_b}-B_*)|
 \le C B_*^{11/12}\min\{|\er|^{1/2},|\er|/B_*\}
 \le C|\er|^{23/24}
\end{equation*}
with value zero at $B_*=0$.
Hence $|v|\le CS^{-2000}|\er|^{23/24}$ on the support.
Using~\eqref{eq:localerr},
\begin{equation*}
 \int_{\{\chi=1\}} |v|^3\,\dd s
 \le CS^{-6000}\|\er\|_\infty^{7/8}\|\er\|_2^2
 \le CS^{-6010}\BB^{31/8}.
\end{equation*}
The norms here are restricted to the same region.

For the first two terms in~\eqref{eq:projexp}, both $f$ and $f'$ vanish off the window.
Inside, they have factors $B_*^8$ and at least $B_*^7$, respectively, times functions with $C^2$ bounds $CS^{-2000}$ by~\eqref{eq:profile6}.
When $|\er|\le c B_*^2$ the first three derivatives in the square-root perturbation cost at most $C B_*^{1-2i}$ for derivative $i$.
In the product these losses are absorbed by the vanishing factors, even for $v^2$.
Thus the expansions through order two have remainder bounded by $C S^{-20000}|\er|^3$.
For $|\er|>c B_*^2$ the same bound follows directly.
In fact the terms themselves are bounded by $CS^{-2000} B_*^7$ since the displacement is bounded, and their coefficients of orders $i=1,2$ by $CS^{-10000}B_*^{7-2i}$.
These coefficients extend by zero with two derivatives across the edges, since $B_*$ has a zero of order twelve there and the remaining factors have bounded derivatives with the indicated polynomial losses.
Their $C^2$ norms are at most $C S^{-20000}$.
Now use~\eqref{eq:linlocal}, with $\dd F_\ell$ a polynomial form in $y$, and~\eqref{eq:localerr} for the remainder.
The expansion and remainder bounds give~\eqref{eq:move6}.
\end{proof}
\creditB{Estimated the change of the signed averages under projection, including the square-root singularity of a pair at a window boundary.}

\subsection{The scale at which an error could first occur}\label{sub:transfer6}
\revision{modified}{Used the renamed exponent in the transfer bound and connected the estimate to the final contradiction.}
For the horizontal system~\eqref{eq:frame6}--\eqref{eq:metric}, use the observations and terminal states above, with initial primitive vector $\zeta_*$.
Suppose a competitor of length $L\le3T$ has $\BB\le C_0h_n$.
Then
\begin{equation}\label{eq:transfer6}
 E_n(\widehat c,\zeta_*)\le\BB S_n .
\end{equation}
In fact, put $S=S_n$ and $h=h_n$.
Each row of~\eqref{iv:data} before normalization is bounded on the projection by $CS^{-2\cdot10^6}\BB^{7/2}$ by Lemmas~\ref{lem:local6} and~\ref{lem:move6}, using $|d_{n,e,\epsilon,\ell}|\le S^{-1}$.
Dividing the first four rows by $h^2$ and summing the fixed finite list gives
\begin{equation*}
 E_n(\widehat c,\zeta_*)\le CS^{-2\cdot10^6}\BB^{7/2} h^{-2}
 \le C'\BB S^{\Lambda/2-2\cdot10^6}\le\BB S .
\end{equation*}
The last inequality uses $\Lambda\ge10^{10}$ and holds for all sufficiently large $X_j$, including when $\BB=0$.
\creditB{Checked that the only loss at the kink scale is division by $h^2$, which the mixed-primitive estimate can accommodate.}

\subsection{The geodesic and its degree}\label{sub:finish6}
\revision{modified}{Removed the color markup from the remark on tangents and its bibliographic reference.}
\revision{modified}{Identified the two horizontal tangent lines in the nilpotent approximation and obtained a nonconstant limiting control at the larger scales using the profile of Lemma~\ref{ic:main}.}
\revision{modified}{Distinguished the two primitive states in the clock direction, checked the degree on the final restriction and wrote the unit-speed normalization explicitly.}
\begin{proof}[Proof of Theorem~\ref{thm:result}]
We specify the choices in order.
Fix $\Lambda=10^{10}$, the shapes of Subsection~\ref{sub:profiles} and the list of monomial forms in Subsection~\ref{iv:problem}.
Reserve the finite number of pairs for all data slots as in Subsection~\ref{sub:store}, counting even unused pairs, so the metric~\eqref{eq:compmetric} is fixed.
Choose $P,A_0$ as in Proposition~\ref{iv:main}.
Choose the initial index with $X_j$ sufficiently large for both that proposition and the uniform error estimates, using $C_0=16/\kappa$ in~\eqref{eq:transfer6}.
All constants in those estimates depend only on the fixed lists, shapes and bounds, since the ideal initial data are uniformly bounded, the possible assignments on each lobe have the same derivative bounds, and the powers of the polynomial forms are fixed.
In particular they do not require a prior choice of the variational minimizers.
Take the successive rows, their targets and an infinite minimizing pair $(c_*,\zeta_*)$ as in Proposition~\ref{iv:main}.
Use their bits to specify the clock pairs.

Lift $c_*$ by adjoining the prescribed clock coordinates at its value of $t$, the zero auxiliary free coordinates and the successive integrals~\eqref{eq:frame6}.
The states used are the monomial primitives, the observations of~\eqref{eq:obsclock} and~\eqref{eq:meter6} with~\eqref{eq:mixed}, the two integrals~\eqref{eq:code6} per phase pair and the paired integrals~\eqref{eq:paircode}.
They start at zero except for the initial primitive vector and the specified initial values of the paired integrals.
The extra unperturbed state starts at zero as well.
By~\eqref{eq:compmetric} and Proposition~\ref{iv:main}\ref{iv:min} the resulting path has speed one and length $L_*<3T$.
All observed quantities vanish on the entire lift.

\emph{Minimality.}
If a shorter competitor exists, take it at unit speed and write $L<L_*$ for its length.
By~\eqref{eq:length6} the projected pair $(\widehat c,\zeta_*)$ is admissible and satisfies
\begin{equation}\label{eq:strict}
 \LL_{j-1}(\widehat c,\zeta_*)<\mu-\kappa\BB/2 .
\end{equation}
Here the endpoint rewards and the cost of the initial primitive are unchanged, the reference penalties vanish, and $\BB\le5L$ is small.
Choose $X_j$ large enough that $A_0\sum_{i\ge j} S_i<\kappa/4$.
There must be a first index $n$ with $E_n(\widehat c,\zeta_*)>\BB S_n$.
Otherwise~\eqref{iv:cost} and~\eqref{eq:strict} give \(\LL_\infty(\widehat c,\zeta_*)<\mu\).
At the first such index,~\eqref{iv:cost} and Proposition~\ref{iv:main}\ref{iv:tail} give
\begin{equation*}
 \mu_{n-1}\le\LL_{n-1}(\widehat c,\zeta_*)<\mu-\kappa\BB/4,\qquad
 \mu-\mu_{n-1}\le4h_n .
\end{equation*}
Thus $\BB\le16h_n/\kappa$, and~\eqref{eq:transfer6} yields the contradiction.
The argument also covers \(\BB=0\).
The competitor was free to cross \(t=0\) at any point.

\emph{Degree.}
Use the polynomial frame of lifts of coordinate directions in~\eqref{eq:frame6}, before normalizing the clock direction.
The lifts of the additional free coordinates are
$X_{\mathfrak a}=\partial_{\mathfrak a}$ and $X_{c_i}=\partial_{c_i}+\mathfrak a^6\partial_{W_i}$.
The only coefficient of $X_t$ depending explicitly on $\mathfrak a$ is $\mathfrak a^2\partial_{\mathfrak A}$.
Hence
\begin{equation}\label{eq:flag6}
 [X_{\mathfrak a},[X_{\mathfrak a},X_t]]=2\partial_{\mathfrak A},\qquad
 \ad_{X_{\mathfrak a}}^6 X_{c_i}=6!\,\partial_{W_i}.
\end{equation}
The frame projects onto the coordinate basis in the free variables.
The brackets in~\eqref{eq:flag6} give all remaining coordinate directions at every point.
Thus $\Delta^7=TM$ and no degree can exceed six.

\Needspace{9\baselineskip}
For the opposite bound, let \(Q_0\) be the real part of \(Q\) in~\eqref{eq:obsclock}.
Write \(Q_t\) and \(Q_{tt}\) for the two successive primitive states of \(Q_0\) in the clock direction in~\eqref{eq:mixed}, and let \(W_k\) be the state observing \(Q_{tt}\).
The subscripts specify the variables of integration.
If \(c_i,c_j,c_k\) are the free coordinates associated with these three states, their horizontal equations are
\begin{equation}\label{eq:degree6states}
 \begin{aligned}
  \dd Q_t    &= Q_0\,\dd t+\mathfrak a^6\,\dd c_i,\\
  \dd Q_{tt} &= Q_t\,\dd t+\mathfrak a^6\,\dd c_j,\\
  \dd W_k    &= Q_{tt}^2\,\dd t+\mathfrak a^6\,\dd c_k .
 \end{aligned}
\end{equation}
Along the lifted minimizer, \(\mathfrak a=Q_0=0\), so the first two equations and the zero initial values give \(Q_t=Q_{tt}=0\).
The coefficients of $\partial_{W_k}$ and their first derivatives vanish there, so the constant covector $\dd W_k$ annihilates $\Delta$ and solves the adjoint equation.
Normalizing $X_t$ preserves both properties.
All horizontal derivatives of $Q_{tt}$ through order two vanish there.
Indeed, by~\eqref{eq:degree6states}, a frame derivative of \(Q_{tt}\) is zero, \(Q_t\) or \(\mathfrak a^6\), and a further derivative vanishes there since \(Q_0=\mathfrak a=0\).
A word in the frame of length at most six applied to $W_k$ leaves at most five derivatives of $Q_{tt}^2$ or $\mathfrak a^6$ after the first operation.
For the square, at least one factor $Q_{tt}$ receives at most two derivatives in every product term.
For the sixth power, at least one factor $\mathfrak a$ is undifferentiated.
Thus every such word vanishes on the reference path, and so does every bracket of these lengths applied to $W_k$.
It follows that $\dd W_k$ annihilates the flag through length six along the whole path, proving equality.

\medskip\noindent\emph{The interior point.}
Take the zero of the strictly increasing clock as the origin of arclength and consider the two difference quotients
\begin{equation}\label{eq:secants6}
 \frac{x_1(\ell_n)-x_1(0)}{\ell_n},\qquad
 \frac{x_1(-\ell_n)-x_1(0)}{-\ell_n}.
\end{equation}
Each quotient is the mean of \(x_1'\) over the corresponding interval.
By~\eqref{iv:means}, both differ from \((-1)^{n+1-j}/16\) by at most \(1/32\), since \(X_j\) was chosen sufficiently large.
Since \(\ell_n\to0\), the sign alternation in~\eqref{eq:secants6} rules out both one-sided derivatives.
In fact, the entire lift \(\widetilde\Gamma\) has two distinct tangent lines in these coordinates.
Along the two subsequences at the end of the proof of Proposition~\ref{iv:main}\ref{iv:sing}, the velocities \(c_*'(\ell_n\,\cdot)\) converge in \(L^2_{\rm loc}\) to constants.
The rescaled velocities of the extra clock coordinates converge to zero in \(L^\infty_{\rm loc}\), since their derivatives in \(t\) vanish at zero and \(|\dot t|\le1\).
All remaining free velocities vanish.
By the smoothness of the frame in~\eqref{eq:frame6}, the full velocities thus converge in \(L^2_{\rm loc}\) along both subsequences.
Integrating gives two locally uniform limits of \((\widetilde\Gamma(\ell_n s)-\widetilde\Gamma(0))/\ell_n\).
The limiting directions have positive clock components and opposite signs in the first planar component, so the lines are distinct.

Since a shortening of any subarc would shorten the entire path, its arclength parametrization is an isometric embedding.
Choose \(\ell>0\) with \([-\ell,\ell]\) contained in the arclength domain, put \(\Gamma(s)\coloneq\widetilde\Gamma(\ell s)\) for \(s\in[-1,1]\), and multiply the horizontal norm by \(1/\ell\).
The rescaled curve has unit speed and neither one-sided derivative exists at zero.
The bracket computation and the abnormal lift remain valid on the restriction, so the degree of abnormality is still six.
\end{proof}
\creditB{Proved minimality across a free crossing, exhibited an abnormal covector attaining the upper bound, and verified the oscillation of both one-sided secants.}

\Needspace{21\baselineskip}
\begin{remark}[Tangents at the interior point]\label{rem:tangents6}
Consider the geodesic \(\Gamma\) of Theorem~\ref{thm:result} at time~\(0\).
By Monti, Pigati and Vittone~\cite[Proposition~3.8 and Remark~3.13]{MPV}, tangents correspond to weak \(L^2_{\rm loc}\) limits of rescaled controls in an orthonormal frame, and horizontal lines correspond to constant controls.
Let \(u\) be the control of \(\Gamma\) in the orthonormal frame obtained by normalizing the lifts in~\eqref{eq:frame6} for the rescaled metric.
Since \(g_*(0)=1\) and the extra clock velocities tend to zero,~\eqref{eq:metric} gives
\[
 u\big((\rho/\ell)s\big)=\big(c_*'(\rho s),\,0\big)+o(1)
 \qquad\text{in }L^\infty_{\rm loc}(\R)\quad\text{as }\rho\downarrow0 .
\]
The two constant limits obtained at scales \(\rho=\ell_n\) in the proof of Theorem~\ref{thm:result} therefore give two distinct horizontal lines.

Now take \(\rho=h_n\).
By boundedness, pass to a subsequence along which the rescaled controls converge weakly in \(L^2_{\rm loc}\) and \(p_n(0)\to(b,\gamma,ae)\), with \(a\ge1/32\) and \(|e|=1\), in the notation of Proposition~\ref{iv:main}\ref{iv:sing} and its proof.
By Lemma~\ref{ic:main}\ref{ic:ii}, \(s_*/h_n\to0\), so~\eqref{ic:shape} gives \(r(h_ns)\to\sech(2a^2s)\) locally uniformly.
Also \(p_n(h_ns)\to(b,\gamma,ae)\) locally uniformly since \(h_n\Lip(p_n)\le C h_n S_n^{-1/100}\to0\).
By Lemma~\ref{ic:main}\ref{ic:iv}, replacing \(c_*'(h_n\,\cdot)\) by \(K(h_n\,\cdot)\) gives a squared \(L^2\) error at most \(C h_n S_n^{-1/2}=o(1)\) on each compact interval.
Projecting the planar part of~\eqref{ic:K} onto \(e\) yields
\[
 \langle x'(h_n s),e\rangle\longrightarrow
 a\bigl(1-2\sech^2(2a^2s)\bigr)\qquad\text{in }L^2_{\rm loc}(\R).
\]
The limiting clock component is the positive constant \(b\), whereas the displayed component varies with \(s\).
Hence even the projection of the tangent onto these two horizontal coordinates is not contained in a line.
\end{remark}

\medskip
\noindent\textit{Preparation of the note.}
The proofs were prepared with the assistance of OpenAI's Codex.
The \LaTeX{} source records the contributions to each subsection.

\subsection*{Funding}\label{sub:funding}
\hexrevision{created}{Recorded the Swiss National Science Foundation grant supplied by Enrico Le Donne.}
Enrico Le Donne has been partially supported by the Swiss National Science Foundation (grant 200021-204501 `{\it Regularity of sub-Riemannian geodesics and applications}').

\clearpage
\fancyhead[R]{\small References}
\begingroup
\small

\bigskip
\noindent\textsc{Enrico Le Donne}\par\nobreak
\noindent Department of Mathematics, University of Fribourg, Ch. du Musée 23, 1700 Fribourg\par\nobreak
\noindent\href{mailto:enrico.ledonne@unifr.ch}{\nolinkurl{enrico.ledonne@unifr.ch}}\par

\medskip
\noindent\textsc{Lev Lokutsievskiy}\par\nobreak
\noindent Steklov Mathematical Institute of Russian Academy of Sciences, Moscow, Russia\\
HSE University\par
\endgroup
\end{document}